\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,xcolor,booktabs}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[left=23mm,right=23mm,top=21mm,bottom=21mm]{geometry}
\definecolor{ink}{HTML}{133956}
\definecolor{teal}{HTML}{006862}
\usepackage[colorlinks=true,urlcolor=teal,citecolor=teal,linkcolor=teal]{hyperref}
\definecolor{aidisclosure}{HTML}{DB1745}
\hypersetup{pdftitle={Critical sets, homogeneous profiles and tangents to planar p-torsion},bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\A}{\mathcal A}
\newcommand{\cof}{\operatorname{cof}}
\newcommand{\ZZ}{\mathcal Z}
\newcommand{\R}{\mathbb R}
\newcommand{\BMO}{\mathrm{BMO}}
\newcommand{\VMO}{\mathrm{VMO}}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\sk}{\operatorname{skew}}
\newcommand{\av}{\mathop{\rlap{\kern.04em\raise.04ex\hbox{\rule[.43ex]{.48em}{.48pt}}}\int}\nolimits}
\newcommand{\osc}{\operatorname{osc}_2}
\newcommand{\diver}{\operatorname{div}}
\newcommand{\sub}[1]{\par\smallskip\noindent\textbf{\color{ink}#1.}\enspace}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\title[Critical sets and planar $p$-torsion]{Critical sets, homogeneous profiles\\
and tangents to planar $p$-torsion}

\author[M. Barchiesi]{Marco Barchiesi}
\address[M. Barchiesi]{Universit\`a degli Studi di Trieste,
Dipartimento di Matematica, Informatica e Geoscienze,
Via Valerio 12/1, 34127 Trieste, Italy}
\email{barchies@gmail.com}

\author[C. Nitsch]{Carlo Nitsch}
\address[C. Nitsch]{Universit\`a degli Studi di Napoli Federico II,
Dipartimento di Matematica e Applicazioni ``R. Caccioppoli'',
Via Cintia, Complesso Universitario Monte S. Angelo, 80126 Napoli, Italy}
\email{c.nitsch@unina.it}

\date{30 December 2026}

\newcommand{\AIstatement}{%
  \par\addvspace{1.25\baselineskip}%
  \begingroup
  \normalfont\Small
  \centering
  \hypersetup{linkcolor=aidisclosure}
  \noindent AI Statement.\quad
{\color{aidisclosure} ChatGPT 6.3 Astra (OpenAI)
developed the proofs, with no substantial human assistance.\par}
  \endgroup
  \vspace{.5\baselineskip}}
\AddToHook{cmd/@setabstract/before}{\AIstatement}

\begin{document}
\begin{abstract}
Let $p>2$, $p'=p/(p-1)$, and let $u$ solve $-\Delta_p u=1$ with zero boundary
values. On a disk the stress $\A=|Du|^{p-2}Du$ has derivative
$-I_2/2$ at the center. On every noncircular ellipse we prove that
$D\A(0)=-e\otimes e$, where $e$ points along the short axis.
The mean oscillation of $D\A$ tends to zero on shrinking centered balls
and has a positive limit on suitable balls
approaching along the long axis. The Hessian is locally square
integrable on a disk for every $p>2$ and on a noncircular ellipse
exactly for $2<p<4$.

On every bounded convex planar domain the deficit from the unique maximum
has a unique $p'$-homogeneous tangent in $C^1_{\loc}$. The tangent
determines the sharp local integrability exponent of the Hessian.
In the rank-one case $D^2\A$ belongs locally to weak $L^{p'}$ and
fails to belong to $L^{p'}$ near the maximum. The stress is locally
Lipschitz. The sharp upper threshold for differentiability at the
maximum on all such domains is $9/2$. It rises to $8$ under central
symmetry and is $m^2/2$ under a rotation of order $m\ge3$.

The proof uses a shifted Legendre transform and a classification
of planar homogeneous solutions. In arbitrary dimension we obtain
a lower bound, uniform in the semiaxes, for the oscillation of the
skew part of $D\A$ on nonspherical ellipsoids. For continuous nonzero
forcing, little Zygmund regularity of the stress implies bilateral
Reifenberg flatness of the critical set with vanishing constant.
\end{abstract}
\maketitle

\tableofcontents
\section{Introduction}

\sub{From a disk to an ellipse}
Consider the torsion problem
\[
 -\Delta_p u_\varepsilon=1\quad\text{in }E_\varepsilon,\quad
 u_\varepsilon=0\quad\text{on }\partial E_\varepsilon,\quad
 E_\varepsilon=\left\{x\in\R^2:
          \frac{x_1^2}{(1+\varepsilon)^2}+x_2^2<1\right\},
 \quad \varepsilon\ge0 .
\]
Fix $p>2$ and write $\A_\varepsilon=|Du_\varepsilon|^{p-2}Du_\varepsilon$.
The only critical point is the origin for every $\varepsilon$.
On the disk $\A_0(x)=-x/2$. Lengthening the horizontal axis
by any positive amount makes the horizontal component of the
stress vanish to first order at the center. More precisely,
\[
 D\A_\varepsilon(0)=
 \begin{cases}
 -I_2/2 &\text{if }\varepsilon=0,\\
 -e_2\otimes e_2 &\text{if }\varepsilon>0 .
 \end{cases}
\]
The two matrices have trace $-1$ and their Frobenius distance is
$1/\sqrt2$, independently of $\varepsilon>0$. Thus the derivative
at the maximum is discontinuous under this smooth deformation
of the domain.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth]
\foreach \offset/\kind in {0/0,7.35/1}{
 \begin{scope}[xshift=\offset cm]
 \draw[teal!55,line width=.55pt,fill=teal!3] (0,0) circle[radius=1.42cm];
 \ifnum\kind=1
   \draw[teal!65,densely dashed] (-1.42,0)--(1.42,0);
 \fi
 \foreach \i in {-2,-1,0,1,2}{
  \foreach \j in {-2,-1,0,1,2}{
   \pgfmathsetmacro{\xa}{.465*\i}
   \pgfmathsetmacro{\ya}{.465*\j}
   \ifnum\kind=0
     \ifnum\numexpr\i*\i+\j*\j\relax>0
      \draw[-{Stealth[length=.88mm,width=.8mm]},ink,line width=.52pt]
        (\xa,\ya)--({.775*\xa},{.775*\ya});
     \fi
   \else
     \ifnum\j=0
       \fill[teal] (\xa,0) circle[radius=.9pt];
     \else
       \draw[-{Stealth[length=.88mm,width=.8mm]},ink,line width=.52pt]
         (\xa,\ya)--(\xa,{.55*\ya});
     \fi
   \fi
  }
 }
 \fill[ink] (0,0) circle[radius=1.4pt];
 \end{scope}
}
\node[anchor=west,text=ink,font=\small\bfseries] at (1.66,.47) {Disk};
\node[anchor=west,font=\small] at (1.66,0) {$(-x_1/2,-x_2/2)$};
\node[anchor=west,text=teal,font=\small] at (1.66,-.47) {Rank two};
\node[anchor=west,text=ink,font=\small\bfseries] at (9.01,.47) {Ellipse, $\varepsilon>0$};
\node[anchor=west,font=\small] at (9.01,0) {$(0,-x_2)$};
\node[anchor=west,text=teal,font=\small] at (9.01,-.47) {Rank one};
\end{tikzpicture}
\caption{The tangent stresses $x\mapsto D\A_\varepsilon(0)x$ on the
same unit disk. The dashed diameter consists of zeros of the
rank-one tangent. The actual stress vanishes only at the center.}
\label{fig:tangents}
\end{figure}

For $p\ge4$ the same deformation destroys local square integrability
of the Hessian at zero. The source and the critical set stay fixed.

\sub{The tangent at the torsion maximum}
Throughout, $\Omega\subset\R^n$ is open, $n\ge2$, $p>2$, and
\[
 K=p-1,\qquad \alpha=1/K,\qquad q=p'=p/(p-1)=1+\alpha .
\]
For a scalar weak solution $u\in W^{1,p}_{\loc}(\Omega)$ we write
\begin{equation}\label{pde}
 A(z)=|z|^{p-2}z,\qquad \A=A(Du),\qquad -\diver\A=f.
\end{equation}
We distinguish the spatial derivative $J=D\A$, $J_{ij}=\partial_j\A_i$,
from the constitutive derivative $D_z A$. A critical point is a zero
of the stress. Translate a maximum to zero and put $U=u(0)-u$.
The stress of this deficit is $S=A(DU)=-\A$, so $\diver S=f$.
A tangent is a $C^1_{\loc}$ limit along a sequence of rescalings
\[
 U_r(x)=r^{-q}U(rx),\qquad A(DU_r)(x)=r^{-1}S(rx),\qquad r\downarrow0 .
\]
This scaling preserves the constant source. When $U_r$ converges
to $U_0$, the stress is differentiable at zero exactly when
$A(DU_0)$ is linear, by uniform convergence on the unit circle.

\begin{theorem}[Torsion in the plane]\label{thm:ellipse-tangent}
Let $p>2$ and let $u\in W^{1,p}_0(\Omega)$ solve $-\Delta_p u=1$
weakly in a bounded convex domain $\Omega\subset\R^2$. The maximum
is unique. Translate it to the origin and set $U=u(0)-u$. Then $U$
is convex near zero, with $D^2U>0$ in a punctured neighborhood.
The rescalings $U_r$ converge in $C^1_{\loc}(\R^2)$ to a single
$q$-homogeneous profile $U_0$ solving $\Delta_p U_0=1$.
The stress $\A=A(Du)$ is Lipschitz near zero.

If $\Omega$ is a noncircular ellipse and $e$ is a unit vector
along its shorter axis, then for every $p>2$
\begin{equation}\label{eq:ellipse-tangent}
 U_0(x)=|x\cdot e|^{q}/q,\qquad
 D\A(0)=-e\otimes e,\qquad
 \lim_{r\downarrow0}\av_{B_r}|D\A+e\otimes e|^2=0.
\end{equation}
Nevertheless $D\A$ fails to belong to $\VMO$ in every neighborhood
of zero.

For every bounded convex planar domain $\A$ is differentiable at
zero if $2<p\le9/2$. Under central symmetry, in particular under
reflection in two perpendicular axes, it is differentiable there
if $2<p\le8$. Above each threshold there is a smooth strictly
convex domain in the corresponding class where differentiability fails.
\end{theorem}

On the long axis of an ellipse, at distance $d$ from the center,
Proposition~\ref{prop:layers} identifies a limiting stress profile
on balls of radius comparable to $d^{p-1}$. On these balls the
mean oscillation of $D\A$ tends to a strictly positive number
depending only on $p$. Their relative area in $B_{2d}$ is
$O(d^{2(p-2)})$, which explains why \eqref{eq:ellipse-tangent}
misses the oscillations. A rotation of order at least three
excludes this rank-one behavior.

\begin{corollary}[Rotations of order at least three]\label{cor:rotations}
In the setting of Theorem~\ref{thm:ellipse-tangent}, assume that
$\Omega$ is invariant under a rotation by $2\pi/m$ for an integer
$m\ge3$. If $2<p\le m^2/2$, the tangent is radial,
\[
 U_0(x)=2^{-\alpha}|x|^{q}/q,\qquad D\A(0)=-I_2/2,
\]
and $\A$ is $C^1$ near the maximum. For each $p>m^2/2$ there is a
smooth strictly convex domain with this symmetry on which $\A$
fails to be differentiable at the maximum.
\end{corollary}

\sub{Sharp local Sobolev exponents}
The planar estimate of Ara\'ujo, Teixeira and Urbano \cite{ATU}
gives the optimal H\"older exponent $\alpha$ for $Du$ under bounded
forcing. In particular, at a maximum of torsion,
$|Du(x)|=O(|x|^\alpha)$ and $U(x)=O(|x|^q)$. The limiting shape
at this scale determines an additional exponent. By
Corollary~\ref{cor:hessian}, in a sufficiently small ball $V$
about the maximum one has
\[
 D^2u\in L^{s_*,\infty}(V)\setminus L^{s_*}(V),\qquad
 s_*=\begin{cases}
       p/(p-2)&\text{for a one-dimensional tangent},\\
       2(p-1)/(p-2)&\text{for a strictly convex tangent}.
     \end{cases}
\]
The two endpoints differ by one. For the family
$E_\varepsilon$ of Figure~\ref{fig:tangents} this gives
\[
 u_\varepsilon\in W^{2,2}_{\loc}(E_\varepsilon)
 \quad\Longleftrightarrow\quad
 \varepsilon=0\ \text{or}\ 2<p<4 .
\]
In the rank-one case we also prove that
$D^2\A\in L^{q,\infty}(V)\setminus L^q(V)$
(Corollary~\ref{cor:stresssecond}). The lower bound comes from
packing disjoint balls at the smaller scale just described.

\sub{Why homogeneous profiles determine the thresholds}
The $q$-homogeneous solutions of $\Delta_p U=1$ in the plane fall
into three classes. The one-dimensional and radial profiles have
linear stress. Every other profile has a least angular period $2\pi/k$,
with exactly one profile up to rotations for each integer
$3\le k<\sqrt{2p}$ (Theorem~\ref{thm:profiles}). Symmetry restricts
the possible periods as follows.

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Domain symmetry & First possible $k$ & Differentiability guaranteed\\
\midrule
None required & $3$ & $2<p\le9/2$\\
Half-turn & $4$ & $2<p\le8$\\
Rotation by $2\pi/m$, $m\ge3$ & $m$ & $2<p\le m^2/2$\\
\bottomrule
\end{tabular}
\end{center}
Since $k<\sqrt{2p}$ is strict, each upper endpoint belongs to the
guaranteed range. Individual domains can retain differentiability
above these thresholds.

To explain this list, let $F(z)=|z|^p/p$. Where the gradient is
locally invertible, subtracting $F$ from the local Legendre transform
of $U$ produces a potential $G$ satisfying
\[
             \det D^2G=(p-1)|z|^{2p-4}.
\]
On the convex branch the angular equation is the support function
equation classified by Andrews \cite{Andrews03}.
Luo and Shvydkoy \cite{LS17} obtained the corresponding count
for the homogeneous Monge--Amp\`ere equation. Section~\ref{sec:profiles}
establishes the correspondence for the forced $p$-Laplace equation.
It treats the zeros of $DU$ separately and uses a winding argument
to exclude an orientation-reversing branch. Appendix~\ref{app:period}
gives a direct period calculation, including the linearized kernel.

At an isolated minimum of a convex solution the asymptotics of
Daskalopoulos and Savin \cite{DaskSavin09} give the possible
subsequential limits. In the case of two-sided power growth,
connectedness selects a single rotation orbit. We then linearize
on the punctured plane and prove a summable bound on the changes
of rotation (Section~\ref{sec:unique}). Corollary~\ref{cor:dualunique}
also gives uniqueness of the homogeneous blow-up in fixed coordinates
for the corresponding Monge--Amp\`ere problem.

To apply this analysis to torsion we need convexity of $U$ itself
near its minimum. In Section~\ref{sec:planartorsion} we start from
power concavity \cite{Saka87} and uniqueness of the planar maximum
\cite{BMS23}. We use connectedness of the two sign sets of directional
derivatives twice, first to prove positive curvature of an interior
level and then to exclude a singular Hessian at nearby noncritical
points. The argument applies to bounded convex planar domains with
corners.

\sub{Critical sets and oscillation in arbitrary dimension}
Sections~\ref{sec:geometry} and~\ref{sec:ellipsoids} explain the
obstruction to vanishing mean oscillation. Where $f$ is continuous
and nonzero, vanishing second differences in the sense of
\eqref{geo:little} force $\A$ at a critical point to be approximated
to first order by a multiple of an orthogonal projection. Its rank
$k$ is locally fixed, and the critical set has local dimension $n-k$
(Theorem~\ref{geo:main}). An isolated zero forces full rank and hence
a radial approximation. On a nonspherical ellipsoid a positive angular
derivative rules this out quantitatively (Theorem~\ref{thm:ellipsoids}).

For these ellipsoids we prove $D\A\in L^\infty_{\loc}$ directly
from power concavity. Thus the loss of VMO occurs even for locally
Lipschitz stress. The oscillation argument itself requires only a
local $L^2$ bound, which we also establish directly.

\sub{Results on torsion used below}
We recall the precise forms needed for constant forcing.
The torsion function of a bounded convex domain is positive and
$u^{1-1/p}$ is concave, including for nonsmooth domains
\cite[Theorem~2 and Remark~(6.17)]{Saka87}.
In the plane a positive $C^1$ torsion solution with convex superlevel
sets on a bounded convex domain has a unique maximum
\cite[Theorem~1.1]{BMS23}. In applying this theorem the reaction is
$f(t)=1$, so $f(t)/t^{p-1}$ is decreasing on $(0,\infty)$.
In any dimension, on a smooth bounded domain symmetric and convex
in each of $n$ orthogonal coordinate directions, a positive torsion
solution in $C^1(\overline\Omega)$ has critical set $\{0\}$
\cite[Theorem~1.3]{DS06}. Here the constant reaction is positive
and locally Lipschitz. The dual Monge--Amp\`ere results are recorded
separately in Section~\ref{sec:dual-input}.

\sub{Notation}
For $s>1$, membership of $H$ in $L^{s,\infty}(V)$ means that
$\sup_{\lambda>0}\lambda^s|\{x\in V:|H(x)|>\lambda\}|<\infty$.
For derivatives of vector fields we use the Euclidean norm of the
array of components.
In particular the matrix norm is the Frobenius norm. Write
$\sk J=(J-J^{\mathsf T})/2$. For a ball $B$ put
\[
 (H)_B=\av_B H,\quad
 \osc(H;B)=\left(\av_B|H-(H)_B|^2\right)^{1/2},\quad
 [H]_{\BMO_2(V)}=\sup_{B\subset V}\osc(H;B).
\]
Local VMO means that these oscillations tend to zero uniformly as
the radii tend to zero on relatively compact subsets. Unless specified
otherwise, balls in a rescaling are centered at zero. We write
$X\asymp Y$ for two nonnegative quantities bounded above and below by
positive constant multiples of one another. Curl-free vector fields
are understood in distributions, so $\partial_i H_j=\partial_j H_i$
for each pair of indices.

\section{Geometry at critical points with nonzero forcing}\label{sec:geometry}

Write $\ZZ=\{x:\A(x)=0\}$. A continuous stress belongs locally to
the little Zygmund class if for each compact $L\subset\Omega$,
\begin{equation}\label{geo:little}
 \lim_{r\downarrow0}\sup_{\substack{x\in L\\0<|h|\le r}}
 \frac{|\A(x+h)+\A(x-h)-2\A(x)|}{|h|}=0 .
\end{equation}
This condition holds when $J=D\A\in\VMO_{\loc}$. In fact, for
$B=B_{2|h|}(x)$ with $2B\Subset\Omega$, John--Nirenberg and Morrey's
inequality give
\begin{equation}\label{geo:JN}
 \frac{|\A(x+h)+\A(x-h)-2\A(x)|}{|h|}
 \le C_n\left(\av_B|J-(J)_{2B}|^{2n}\right)^{1/(2n)}
 \le C_n[J]_{\BMO_2(2B)} .
\end{equation}
For the second inequality cover $B$ by a dimensional number of cubes
of side $\operatorname{rad}(B)/\sqrt n$ centered in $B$. Each cube and
its subcubes have circumballs in $2B$, so their mean oscillations are
controlled by the ball seminorm, as is the difference of each covering
cube mean from $(J)_{2B}$. Apply John--Nirenberg on each cube and sum.
The first inequality follows by subtracting an affine map of slope
$(J)_{2B}$ and applying Morrey's inequality, which also gives the
continuous representative. Under local VMO the right side tends to
zero uniformly on compact sets.

\begin{theorem}[Critical sets]\label{geo:main}
Let $p>2$ and $n\ge2$. Suppose $u\in W^{1,p}_{\loc}(\Omega)$
solves \eqref{pde} weakly with continuous $f$, and $\A$ has a continuous
representative satisfying \eqref{geo:little}. Let $x_0\in \ZZ$ with $f(x_0)\ne0$. In a neighborhood of $x_0$
there is a single integer $k\in\{1,\ldots,n\}$ with the following
properties. For $x\in\ZZ$ in this neighborhood and all small $r>0$
there is an orthogonal projection $P=P(x,r)$ of rank $k$ such that
\begin{align}
 \sup_{|z|\le r}\left|\A(x+z)+\frac{f(x)}k Pz\right|&=o(r),
 \label{geo:affine}\\
 \sup_{y\in \ZZ\cap B_r(x)} |P(y-x)|
 +\sup_{\substack{z\in\ker P\\ |z|\le r}}
          \operatorname{dist}(x+z,\ZZ)&=o(r).
 \label{geo:flat}
\end{align}
The errors are uniform in $x$. Thus $\ZZ$ is Reifenberg flat with
vanishing constant in the bilateral sense of \eqref{geo:flat}, and
$\dim_{\mathrm H}(\ZZ\cap B_\rho(x))=n-k$ for each such $x\in \ZZ$
and every sufficiently small $\rho>0$. With
$d(y)=\operatorname{dist}(y,\ZZ)$ one has, as $d(y)\downarrow0$ in
a possibly smaller neighborhood,
\begin{align}
 |\A(y)|&=\left(\frac{|f(y)|}{k}+o(1)\right)d(y),\label{geo:dist}\\
 u(y)&=u(x_0)-\frac{\operatorname{sgn} f(y)}{q}
        \left(\frac{|f(y)|}k\right)^\alpha d(y)^{q}
                     +o(d(y)^{q}).\label{geo:value}
\end{align}
In particular $u$ is locally constant on $\ZZ$. The point $x_0$ is
isolated in $\ZZ$ exactly when $k=n$, in which case
$\A(x_0+z)=-f(x_0)z/n+o(|z|)$.
\end{theorem}

\subsection{Classification of affine stresses}
Let $T=A^{-1}$, so $T(v)=|v|^{\alpha-1}v$ for $v\ne0$ and $T(0)=0$.

\begin{lemma}[Affine stresses]\label{lem:affine}
Suppose $T(b+Mz)$ is curl free on $B_1$ and $M\ne0$. Then
\begin{equation}\label{geo:class}
 M=\frac{\tr M}{k}P,\qquad P b=b,\qquad
 P\text{ is the orthogonal projection onto }\operatorname{im}M,\quad
 k=\operatorname{rank} M .
\end{equation}
\end{lemma}
\begin{proof}
For $a=1-\alpha>0$ the matrix
$(|v|^2 I-a v\otimes v)M$ is symmetric for $v=b+Mz\ne0$,
by differentiating $T$. This polynomial identity holds everywhere.
Its homogeneous part of degree two gives symmetry of
$(I-a e\otimes e)M$ for every unit vector $e\in V=\operatorname{im}M$.
This matrix maps into $V$ and therefore kills $V^\perp$. Invertibility
of $I-a e\otimes e$ gives $M|_{V^\perp}=0$. Averaging over the unit
sphere of $V$ gives symmetry of $M|_V$, which consequently commutes
with every rank-one projection in $V$. Thus $M$ is a nonzero scalar
times the projection $P$ onto $V$. Substitution in the original
identity gives $(I-P)b\otimes Pv=0$ for every $v=b+Mz$, so $P b=b$.
In particular no nonconstant trace-free affine stress is possible.
\end{proof}

\subsection{A uniform correction towards a zero}
We give the quantitative form needed also for sequences of solutions.
Consider continuous fields $H$ on $\overline B_1$ such that $T(H)$ is
curl free and
\begin{equation}\label{geo:approx}
 \sup_{|z|\le1}|H(z)-b-Mz|\le\varepsilon,\qquad
 b=H(0),\qquad |b|\le1,\qquad \tfrac12\le-\tr M\le2 .
\end{equation}
As $\varepsilon\to0$, every such sequence has a subsequence on which
$(b,M)$ converges to a pair satisfying \eqref{geo:class} with
$1/2\le-\tr M\le2$. Indeed, if the slopes diverge, divide $H$ by
$|M|$ and pass to a uniform limit. The limit is a trace-free linear
field with slope of norm one, and its image under $T$ is curl free by
continuity and homogeneity. This contradicts Lemma~\ref{lem:affine}.
With bounded slopes, uniform convergence gives the assertion directly.

It follows that there exists $\varepsilon_0(n,p)>0$ such that
\begin{equation}\label{geo:move}
 \varepsilon\le\varepsilon_0,\quad |b|=\frac1{4n}
 \quad\Longrightarrow\quad
 \min_{|z|\le1/2}|H(z)|\le\frac1{8n}.
\end{equation}
Otherwise a limiting field $b+Mz$ as above vanishes at
$z=-kb/\tr M$, of norm at most $1/2$, a contradiction.

\begin{lemma}[Correction to a zero]\label{lem:correction}
For a continuous stress $\A$ with $T(\A)$ curl free on
$B_{3R}(x_*)$, suppose its rescalings
\[
 H(z)=s^{-1}\A(y+sz),\qquad y\in B_{2R}(x_*),\quad 0<s\le R,
\]
satisfy \eqref{geo:approx} with $\varepsilon\le\varepsilon_0$
whenever $|H(0)|\le1$. For $y\in B_R(x_*)$ with $4n|\A(y)|\le R$
we have
\begin{equation}\label{geo:correction}
 \operatorname{dist}(y,\ZZ)\le4n|\A(y)|.
\end{equation}
\end{lemma}
\begin{proof}
If $d_0=|\A(y)|>0$, take $s=4n d_0$. Since $T(H)$ is a gradient,
\eqref{geo:move} gives $y_1$ with $|y_1-y|\le2n d_0$ and
$|\A(y_1)|\le d_0/2$. Repeat at $y_1$, stopping at a zero if one
is reached. The total displacement is at most $4n d_0$, so all centers
remain in $B_{2R}(x_*)$. The limiting point is a zero by continuity.
\end{proof}

\subsection{Approximation by projections and the geometry of the zero set}
\begin{proof}[Proof of Theorem~\ref{geo:main}]
Fix a smooth even nonnegative kernel $\varphi$ of mass one supported in
$B_1$ and write $\A_s=\varphi_s*\A$, with
$\varphi_s(z)=s^{-n}\varphi(z/s)$. By \eqref{geo:little} and symmetry,
$\|\A_s-\A\|_\infty=o(s)$ and $\|D^2\A_s\|_\infty=o(1/s)$ on compact
subsets. For the latter bound use that the second derivatives of the
kernel are even and have integral zero. Put $M(y,s)=D\A_s(y)$, so
$\tr M(y,s)=-(\varphi_s*f)(y)$. Taylor's formula gives, locally
uniformly in $y$,
\begin{equation}\label{geo:taylor}
 \sup_{|z|\le1}
 \left|s^{-1}\A(y+sz)-s^{-1}\A(y)-M(y,s)z\right|=o(1).
\end{equation}
Divide $\A$ and $f$ temporarily by $f(x_0)$, scaling $u$ by the
corresponding signed factor. Near $x_0$ the new datum lies in $[1/2,2]$.
For a fixed sufficiently small $R$, \eqref{geo:taylor} therefore gives
the hypotheses of \eqref{geo:correction} with $x_*=x_0$. Continuity
at $x_0$ ensures the required smallness of $|\A(y)|$ in a smaller
neighborhood. Restoring the original normalization gives
\begin{equation}\label{geo:coarse}
 d(y)\le 4n|\A(y)|/|f(x_0)|.
\end{equation}

For $x\in \ZZ$ nearby, apply the compactness assertion following
\eqref{geo:approx} to \eqref{geo:taylor} with $y=x$ after the same
normalization. Uniformly as $s\downarrow0$, the distance of
$M(x,s)/\tr M(x,s)$ to the union of the compact sets
\[
 \left\{P/k:\ P=P^{\mathsf T}=P^2,\ \tr P=k\right\},
                   \qquad 1\le k\le n ,
\]
tends to zero. These sets are pairwise disjoint, hence separated.
For each such $x$, continuity in $s$ fixes one rank at all sufficiently
small scales, with a common upper cutoff for the scales. At one fixed
scale below this cutoff, continuity in $x$ gives the same rank for all
$x\in \ZZ$ sufficiently close to $x_0$. Since $\tr M(x,s)\to-f(x)$
uniformly, choosing a nearest projection at each scale gives
\eqref{geo:affine}. Evaluating it on $\ZZ$ gives the first term of
\eqref{geo:flat}. On $x+\ker P$ the stress is $o(r)$, so
\eqref{geo:coarse} gives the second term. If $k<n$, taking
$z\in\ker P$ of length $r/2$ gives distinct zeros arbitrarily close
to $x_0$. If $k=n$, \eqref{geo:affine} with $P=I$ shows that $x_0$
is isolated and gives the asserted expansion.

\sub{Hausdorff dimension}
Let $m=n-k>0$ and fix a small $\tau\in(0,1/32)$.
At all sufficiently small scales both errors in \eqref{geo:flat} are
at most $\tau r/10$. Covering the approximating $m$-plane in $B_r(x)$
by disks of radius $\tau r/4$ shows that $\ZZ\cap B_r(x)$ is covered
by at most $C_n\tau^{-m}$ balls of radius $\tau r$ centered on $\ZZ$.
Conversely take a maximal $5\tau r$-separated set in the plane disk
of radius $r/2$ and move its points to $\ZZ$ by at most $\tau r/10$.
This gives at least $c_n\tau^{-m}$ closed subballs of radius $\tau r$
in $B_r(x)$ centered on $\ZZ$ with mutual gaps at least $\tau r$.
Take the initial radius small so that the sum of the successive
displacements of the centers stays inside the chosen neighborhood.
Iteration of the cover gives the local Hausdorff dimension bound
$\log(C_n\tau^{-m})/\log(1/\tau)$ from above. For the lower bound,
iterate the subball construction from a fixed small ball, keeping
$N=\lfloor c_n\tau^{-m}\rfloor$ children at each step for $\tau$ small enough to have $N\ge2$ and splitting
unit mass equally. The limiting probability measure is supported on
$\ZZ$. Any ball of radius between the radii of generations $j$ and
$j-1$ meets at most $C_n$ parents at generation $j-1$ by separation,
so its mass is at most $C_n N^{1-j}$. The mass distribution bound
gives dimension at least $\log N/\log(1/\tau)$. Let $\tau\downarrow0$
to obtain the dimension assertion.

\sub{Distance and critical values}
For $y$ close to $x_0$ with $d=d(y)>0$, choose a nearest zero $x$ and
put $v=y-x$, $P=P(x,2d)$. Such a zero exists locally since $x_0\in \ZZ$
and $\ZZ$ is relatively closed. By \eqref{geo:flat} the point
$x+(I-P)v$ lies within $o(d)$ of $\ZZ$. Thus $d\le |Pv|+o(d)$, whereas
$|Pv|\le d$. Substitution in \eqref{geo:affine} proves \eqref{geo:dist}.

It remains to show that nearby critical values agree. Uniformly at
nearby $x\in \ZZ$, integration of $Du=T(\A)$ along segments in
\eqref{geo:affine} gives, for $|v|\le r$,
\begin{equation}\label{geo:potential}
 u(x+v)-u(x)=
 -\frac{\operatorname{sgn}f(x)}{q}
       \left(\frac{|f(x)|}{k}\right)^\alpha |P(x,r)v|^{q}
       +o(r^{q}).
\end{equation}
Indeed the error in $Du$ is $o(r^\alpha)$ by the $\alpha$-H\"older
continuity of $T$. Use the $C^1$ representative of $u$ given by its
continuous gradient. If $x,x'\in \ZZ$ are distance $\ell>0$ apart,
\eqref{geo:flat} at scale $2\ell$ places their midpoint within
$o(\ell)$ of $\ZZ$, by first projecting onto $x+\ker P(x,2\ell)$.
Choose $\lambda>1/2$ with $2\lambda^{q}<1$. Every sufficiently short
pair therefore has an intermediate zero within $\lambda\ell$ of
each endpoint. After $j$ subdivisions we have a chain of $2^j$ pairs
in $\ZZ$ of lengths at most $\lambda^j\ell$. Starting in a smaller ball
keeps all points in the chosen neighborhood, since successive displacements
are bounded by a geometric series. By \eqref{geo:potential} the total
variation of $u$ along this chain is bounded by
$C(2\lambda^{q})^j\ell^{q}\to0$. This gives local constancy on $\ZZ$.
Use \eqref{geo:potential} at the nearest zero with $r=2d$ and
$|Pv|=d+o(d)$ to obtain \eqref{geo:value}.
\end{proof}

\section{Constant forcing on ellipsoids}\label{sec:ellipsoids}
On a ball the solution with datum $1$ and zero boundary values has
$\A(x)=-x/n$ in coordinates centered at the origin. Changing just one
semiaxis produces a uniform lower bound on the oscillation of the stress
derivative, however small the change in the semiaxis.

\begin{theorem}[An oscillation gap for torsion]\label{thm:ellipsoids}
Let $n\ge2$, $p>2$ and let $E$ be an ellipsoid centered at $0$ which is
not a ball. For the solution of
\[
  -\Delta_p u=1\quad\text{in } E,\qquad u\in W^{1,p}_0(E),
\]
the only critical point is $0$ and $J=D\A\in L^\infty_{\loc}(E)$.
There exists $c=c(n,p)>0$, independent of the semiaxes, such that for every
$B_R(0)\Subset E$,
\begin{equation}\label{eq:ellipsoid-gap}
 \sup_{\substack{x,x\pm h\in B_R(0)\\ h\ne0}}
 \frac{|\A(x+h)+\A(x-h)-2\A(x)|}{|h|}\ge c,
 \qquad [\sk J]_{\BMO_2(B_R(0))}\ge c.
\end{equation}
In particular $J$ fails to be in $\VMO$ in every neighborhood of $0$,
and $\A$ fails to be $C^1$ there.
\end{theorem}

\begin{proof}
Choose principal coordinates, with
$E=\{\sum_i x_i^2/a_i^2<1\}$ and $a_1>a_2$. Uniqueness gives symmetry
of $u$ under each coordinate reflection. Comparison with torsion on
interior balls gives positivity and, using interior tangent balls, a
strictly negative outer normal derivative on $\partial E$. Comparison with the torsion solution on a containing ball gives boundedness.
Here $u\in C^1(\overline E)$ by boundary regularity \cite{Lieberman88}.
The symmetry and convexity theorem of Damascelli and Sciunzi
\cite[Theorem~1.3]{DS06} gives $\{Du=0\}=\{0\}$. Thus $u$ is smooth
off the origin in $E$ by local uniform ellipticity.

\sub{Estimates across the center}
For the oscillation argument we need only $J\in L^2_{\loc}(E)$.
We first derive this estimate without using power concavity.
Off zero write $J=BD^2u$ with $B=D_zA(Du)$ of condition number $K$.
In a basis diagonalizing $B$, say with eigenvalues $\lambda_i$ and
$H=D^2u$, symmetry of $H$ gives
\[
 |J|^2=\sum_{i,j}\lambda_i^2 H_{ij}^2
       \le K\sum_{i,j}\lambda_i\lambda_j H_{ij}^2=K\tr(J^2).
\]
Since $\diver\A=-1$ is constant, $\diver(J\A)=\tr(J^2)$.
Testing by $\chi^2$, $\chi\in C^\infty_c(E\setminus\{0\})$, and using
Cauchy--Schwarz gives
\[
 \int\chi^2 |J|^2\le4K^2\int |\A|^2|D\chi|^2 .
\]
Multiply a fixed cutoff by one vanishing on $B_\varepsilon$ and
equal to one outside $B_{2\varepsilon}$, with gradient bounded by
$C/\varepsilon$. The added cost is at most
$C\varepsilon^{n-2}\sup_{B_{2\varepsilon}}|\A|^2=o(1)$.
Thus $J$ is locally square integrable across zero. Integration by
parts outside $B_\varepsilon$ identifies it with the weak derivative
since the boundary term tends to zero.

For local boundedness use concavity of $u^{1-1/p}$ \cite{Saka87}.
Off zero, with $M=B^{1/2}D^2uB^{1/2}$, we have
\[
 D^2u\le \frac{Du\otimes Du}{pu},\qquad
 \tr M=-1,\qquad \tr M_+\le \frac{K|Du|^p}{pu}.
\]
Indeed $M$ is bounded above by a positive rank-one matrix with the
indicated trace, since $B\,Du=K|Du|^{p-2}Du$. Here $M_+$ is the
positive part in the spectral decomposition. Conjugation gives
\[
 |J|\le\sqrt K\,|M|\le\sqrt K\,(1+2\tr M_+)
 \le\sqrt K\left(1+\frac{2K|Du|^p}{pu}\right).
\]
The right side is bounded on compact subsets, since $u>0$ and $Du$
is continuous. Thus the weak derivative identified above is locally
bounded.

\sub{Small second differences would force radial behavior}
Suppose the first bound of \eqref{eq:ellipsoid-gap} fails uniformly.
Take a sequence of ellipsoids and radii on which the displayed
supremum tends to zero. The change $u(x)\mapsto s^{-q}u(sx)$
preserves the equation on the rescaled ellipsoid and replaces $\A$
by $s^{-1}\A(sx)$. Thus we can take the balls to be $B_8$. Write
$u_j,\A_j$ for the sequence. We claim that
\begin{equation}\label{eq:ellipsoid-radial}
 \sup_{0<|x|\le1}\frac{|\A_j(x)+x/n|}{|x|}\longrightarrow0 .
\end{equation}

For $y\in B_2$ and $0<s\le1$, mollification as in \eqref{geo:taylor}
gives an affine approximation of $\A_j(y+s\,\cdot\,)/s$ on $B_1$
with slope $M_j(y,s)$ of trace $-1$ and error $o(1)$ as $j\to\infty$,
uniformly in $y,s$. Indeed the error is bounded by a dimensional
constant times the second difference seminorm on $B_8$.
Apply Lemma~\ref{lem:correction} with $R=1$ and $x_*=0$.
Since the only zero is the origin, $|\A_j(y)|\ge |y|/(4n)$ on
$B_1$ for large $j$. For $4n|\A_j(y)|>1$ this bound is automatic.

For any sequence $0<s_j\le1$, the compactness assertion following
\eqref{geo:approx} now gives, on a subsequence,
$\A_j(s_j z)/s_j\to-Pz/k$ uniformly on $\overline B_1$, for a
projection of rank $k$. The lower bound forces $k=n$, hence $P=I$.
As the scales were arbitrary, taking $s_j=|x_j|$ proves
\eqref{eq:ellipsoid-radial}.

\sub{A positive angular derivative excludes the radial limit}
Write $r=|x|$, $\omega=x/r$, $\gamma=1-\alpha$, and put
\[
 B_j=D_zA(Du_j),\qquad B_0=(r/n)^\gamma
       (I_n+(p-2)\omega\otimes\omega),\qquad
 L_j=\diver(B_jD\,\cdot\,),\quad L_0=\diver(B_0D\,\cdot\,).
\]
We have
\begin{equation}\label{eq:ellipsoid-coeff}
 |B_j-B_0|+r|DB_j-DB_0|=o(1)r^\gamma\qquad(0<r\le1/4).
\end{equation}
Indeed, for any sequence $0<r_j\le1/4$, the gradients of
$r_j^{-q}u_j(r_j\,\cdot\,)$ converge uniformly on
$1/4<|x|<4$ to $A^{-1}(-x/n)$ by \eqref{eq:ellipsoid-radial}.
On this annulus they are uniformly bounded away from zero. Each component
solves a homogeneous divergence form equation with uniformly elliptic
coefficients. The interior H\"older estimate, then the interior Schauder
estimate for the same equation, give compactness in $C^1$ on the closed
annulus $1/2\le|x|\le2$. Scaling back gives \eqref{eq:ellipsoid-coeff}.

The derivative $w_j=x_2\partial_1 u_j-x_1\partial_2 u_j$ satisfies
$L_jw_j=0$ off zero by rotation invariance. It vanishes on the two
coordinate faces of $E_j\cap\{x_1,x_2>0\}$. On the curved boundary
there it is strictly positive, since $Du_j$ is a negative multiple of
$(x_i/a_i^2)_i$ and $a_1>a_2$ for the semiaxes of $E_j$.
Thus $w_j>0$ in this region by the strong maximum principle. Indeed a
nonpositive interior minimum would occur away from the origin, where
the operator is locally uniformly elliptic. At the same time,
\eqref{eq:ellipsoid-radial} gives $|w_j|\le C r^{q}$ near zero.

For $Y=\omega_1\omega_2$ one has $-\Delta_{\mathbb S^{n-1}}Y=2nY$.
Choose $0<\sigma<q$ so close to $q$ that
$\Lambda=K\sigma(\sigma+n-2+\gamma)>2n$, possible since the value at $q$ is $np$.
In the cone $x_1,x_2>0$, $Y>\eta$, put $W=Y-\eta$ and
$h=r^{\sigma} W^{1+\varepsilon}$. Direct polar differentiation gives
\begin{align*}
 n^\gamma r^{2-\sigma-\gamma} W^{1-\varepsilon}L_0 h
  &= (\Lambda-2n(1+\varepsilon))W^2
       -2n(1+\varepsilon)\eta W
       +\varepsilon(1+\varepsilon)|\nabla_{\mathbb S^{n-1}}Y|^2 .
\end{align*}
Choose $0<\varepsilon<1$ so the first coefficient is positive, then
$0<\eta<1/8$ sufficiently small. The right side has a strictly positive
lower bound. For $Y\ge1/4$ this follows from $W\ge1/8$, and for
$Y\le1/4$ use
$|\nabla_{\mathbb S^{n-1}}Y|^2=\omega_1^2+\omega_2^2-4Y^2\ge Y$.
Since $r|Dh|+r^2|D^2h|\le C r^{\sigma} W^{\varepsilon-1}$, the bound
\eqref{eq:ellipsoid-coeff} implies $L_j h>0$ throughout the cone
for $0<r<1/4$ and all large $j$.

On its outer cap $r=1/4$ the closed cone stays inside $\{x_1,x_2>0\}$,
so $w_j\ge c_j h$ there for some $c_j>0$. The inequality holds on
the lateral boundary and at the vertex by continuity. The minimum
principle gives it throughout the truncated cone. On the ray
$\omega=(e_1+e_2)/\sqrt2$ this contradicts $|w_j|\le C r^{q}$ as
$r\downarrow0$, since $\sigma<q$. This proves the first lower bound.

\sub{The oscillation is already present in the skew part}
First, the second difference bound implies
$[J]_{\BMO_2(B_R)}\ge c_1(n,p)>0$ for every such $R$.
Indeed the supremum of the second difference quotients on $B_{R/8}$
is at most $C_n[J]_{\BMO_2(B_R)}$ by \eqref{geo:JN}, since
$B_{4|h|}(x)\subset B_R$ for the triples in that supremum.

Set $J_{\mathrm a}=\sk J=(J-J^{\mathsf T})/2$. As $\diver\A=-1$,
$\Delta\A_i=2\sum_k\partial_k (J_{\mathrm a})_{ik}$. In a ball $B_t(y)\subset B_R$,
solve the same Poisson equation for $v$ with zero boundary values there.
Testing with $v$ after subtracting the mean of $J_{\mathrm a}$ gives
$(\av_{B_t(y)}|Dv|^2)^{1/2}\le 2\osc(J_{\mathrm a};B_t(y))$. Harmonic decay applied
to $\A-v$ gives, for $0<\lambda<1/2$,
\[
 \osc(J;B_{\lambda t}(y))
 \le C_n\lambda\osc(J;B_t(y))
      + C_n\lambda^{-n/2}\osc(J_{\mathrm a};B_t(y)).
\]
Fix $C_n\lambda<1/2$. Iterating from radii in
$[\lambda R/2,R/2]$ for $y\in B_{R/2}$ gives
\[
 \limsup_{\rho\downarrow0}[J]_{\BMO_2(B_\rho(0))}
      \le C_n[J_{\mathrm a}]_{\BMO_2(B_R)} .
\]
The initial oscillations are uniformly finite by local square
integrability of $J$. Their contributions decay geometrically, uniformly
in the center and the initial radius.
This proves the second bound of \eqref{eq:ellipsoid-gap}.
\end{proof}

\begin{remark}[Dependence on the exponent]
For fixed $n,p$ the lower bound is independent of eccentricity and
radius. It cannot be uniform as $p\downarrow2$. Indeed, in a frame
whose first vector is parallel to $Du$, the identity
$J=B^{1/2}MB^{-1/2}$ above gives
\[
 |\sk J|=\frac{K-1}{\sqrt{2K}}
      \Big(\sum_{j=2}^n M_{1j}^2\Big)^{1/2}
 \le \frac{K-1}{2\sqrt{2K}}(1+2\tr M_+).
\]
To see the inequality, subtract from $M$ the midpoint of its extreme
eigenvalues times the identity. The operator norm of the result is
$(\lambda_{\max}-\lambda_{\min})/2\le\frac12\sum_i|\lambda_i(M)|
=(1+2\tr M_+)/2$.
Since $\tr M_+\to0$ at the center and the quadratic oscillation on
a ball is at most the root mean square, the limsup of the skew
seminorm in \eqref{eq:ellipsoid-gap} as $R\downarrow0$ is bounded
above by $(p-2)/(2\sqrt{2(p-1)})$.
\end{remark}

\section{Planar homogeneous solutions with constant forcing}\label{sec:profiles}
The failure of continuous differentiability leaves a pointwise question.
Can the stress itself fail to have a derivative at a critical point for
constant forcing? In the plane the homogeneous examples admit a complete
classification. The number of nonradial strictly convex profiles follows from the
open range of periods in Lemma~\ref{lem:period}.

\begin{theorem}[Planar profiles]\label{thm:profiles}
Let $p>2$ and $q=p/(p-1)$. Up to rotations, the $q$-homogeneous weak solutions of
$\Delta_p U=1$ on $\R^2$ are
\[
 U(x)=\frac{|x_1|^q}{q},\qquad U(x)=\frac{2^{-\alpha}|x|^q}{q},
\]
and, for each integer $3\le k<\sqrt{2p}$, exactly one further profile
with least angular period $2\pi/k$. These further profiles are positive
off zero, strictly convex and smooth off zero. Their stresses are
Lipschitz and fail to be differentiable at zero.
\end{theorem}

Thus for every $p>9/2$ one can take $u=1-U$ on the smooth strictly
convex domain $\{U<1\}$ with zero boundary values and datum $1$.
Extension independent of the remaining coordinates gives local examples
in every dimension. For these profiles the mean oscillation of the stress derivative
on balls centered at zero is a strictly positive constant by homogeneity.

\begin{proof}
\sub{A sign identity}
By local gradient regularity \cite{DiB,To2} $U$ is $C^1$ and is smooth where $DU\ne0$.
In polar coordinates write
\[
 U=r^q v(\theta)/q,\qquad b=v'/q,\quad w^2=v^2+b^2,\quad
 N=v^2+K b^2,\quad Z=v-w^p .
\]
On any arc where $w>0$ the equation and the Hessian at $r=1$ are
\[
  (w^{p-2}b)'+2w^{p-2}v=1,\qquad
  D^2U=\begin{pmatrix}\alpha v&\alpha b\\ \alpha b&v+b'\end{pmatrix}
\]
in the polar orthonormal frame. Here $DU=r^\alpha(ve_r+be_\theta)$.
Expanding the divergence equation and differentiating $Z$ give
\[
 N b'=w^{4-p}-2vw^2-q(p-2)vb^2,\qquad
 Z'=qb-pw^{p-2}b(qv+b').
\]
Eliminating $b'$ from the second identity and the determinant gives
\begin{equation}\label{eq:profile-sign}
 Z'=-q(p-2)\frac{vb}{N}Z,\qquad
 \det D^2U=\alpha\frac{w^{4-p}}{N}Z\quad(r=1).
\end{equation}
Since $v^2+Kb^2\ge 2\sqrt K\,|vb|$, the coefficient of $Z$ stays
bounded at endpoints where $w\to0$. On an arc with such an endpoint
the scalar equation for $Z$ and continuity force $Z\equiv0$. Thus if
$w$ has a zero, $Z$ vanishes on every arc where $w>0$.

When $Z=0$ on such an arc, $g=v^{1/q}>0$ satisfies
$(g')^2+g^2=1$. No interval can have $g'=0$, since $v=1$ would violate
the equation. Differentiating on $\{g'\ne0\}$ and using continuity
gives $g''+g=0$. Hence a positive arc between zeros has length $\pi$,
and $g$ cannot be positive on the whole circle. There is no open arc
with $w=0$ by the equation. It follows that the two positive arcs give
$U=|x_1|^q/q$ after rotation. In all remaining cases $w>0$ and $Z$ has
a fixed strict sign.

\sub{A local dual equation}
Let $z=DU(x)$, $F(z)=|z|^p/p$ and use a local inverse of $DU$ to define
\[
 G(z)=x\cdot z-U(x)-F(z),\qquad
 DG=x-DF(z),\qquad D^2G=(D^2U)^{-1}-D^2F(z).
\]
In two dimensions $\det(I-M)=1-\tr M+\det M$.
Since $\tr(D^2F(z)D^2U(x))=1$, this yields
\begin{equation}\label{eq:profile-dual}
 \det D^2G=\det D^2F=K|z|^{2p-4}.
\end{equation}
For the homogeneous Monge--Amp\`ere equation on the right, see also
\cite[\S5]{DaskSavin09}. Euler's identity gives $pG=r^q Z$.
The angle $\varphi$ of $DU(r,\theta)$ has derivative
$\det D^2U/(\alpha w^2)$ at $r=1$, since the radial derivative of $DU$
there is $\alpha DU$. This derivative has fixed strict sign and is periodic in $\theta$,
so the change of angle is a diffeomorphism of the lifted real line. We may use polar coordinates
$(\rho,\varphi)$ for $z$ on this cover and write
\[
 G=\epsilon\rho^p h(\varphi)^p/p,\qquad
 \epsilon=\operatorname{sign} Z,\qquad h>0 .
\]
Indeed $DU$ is homogeneous of degree $\alpha$, and
$h(\varphi)=|Z(\theta)|^{1/p}/w(\theta)$ with $\theta=\theta(\varphi)$. Polar differentiation
gives $\det D^2G=K\rho^{2p-4}h^{2p-1}(h''+h)$, so
\begin{equation}\label{eq:profile-ode}
 h''+h=h^{1-2p}.
\end{equation}

\sub{Exclusion of the negative sign}
If $Z<0$, the lifted gradient angle decreases by $2\pi m$ in one turn
of $x$, for an integer $m\ge1$. Hence $h$ is $2\pi m$-periodic and, as
$\varphi$ increases by $2\pi m$, the angle of $x$ decreases by $2\pi$.
On the other hand $x=D(F+G)$, or in complex notation,
\[
 x=\rho^{p-1}e^{i\varphi}(1-h^p-i h^{p-1}h').
\]
The constant solution $h=1$ is impossible. A nonconstant periodic
solution oscillates between a minimum below $1$ and a maximum above
$1$, with strict monotonicity between consecutive extrema by
\eqref{eq:profile-ode} and uniqueness. Its least period is less than
$\pi$. In fact $H=h^2$ satisfies
\[
 (H')''+\big(4+2(p-2)H^{-p}\big)H'=0
\]
by differentiation using \eqref{eq:profile-ode}, so consecutive zeros
of $H'$ are less than $\pi/2$ apart by Sturm comparison. One period
contains one maximum and one minimum by reflection at the extrema.
There are therefore $N_0>2m$ periods in $2\pi m$. In each period
the factor in parentheses in the formula for $x$ makes one clockwise
turn around zero. From maximum to minimum it moves in the upper
half-plane from the negative real axis to the positive real axis,
and it returns in the lower half-plane. The angle of $x$ consequently
changes by $2\pi(m-N_0)<-2\pi$, a contradiction.

\sub{The convex profiles}
If $Z>0$, then $v>0$ and \eqref{eq:profile-sign} gives $D^2U>0$ off
the origin. The gradient has positive radial component, so its angular
degree is one and $h$ is $2\pi$-periodic. Conversely, for any positive
$2\pi$-periodic solution of \eqref{eq:profile-ode}, set
\[
 G(z)=\rho^p h(\varphi)^p/p,\qquad
 U(x)=(F+G)^*(x)=\sup_z\{x\cdot z-F(z)-G(z)\}.
\]
The positive second radial derivative and \eqref{eq:profile-dual} give
$D^2G>0$ off zero. Both $G$ and $F$ extend as $C^1$ convex functions
through zero. Superlinear growth and strict convexity give a unique
maximizer, nonzero for $x\ne0$, depending smoothly on such $x$.
This produces a $q$-homogeneous function with positive definite Hessian
off zero. Reversing the determinant calculation gives $\Delta_p U=1$
there, and $|A(DU)|=O(r)$ removes the origin in the weak equation.
The correspondence is bijective and commutes with rotations in
both directions. Thus it preserves the least angular period.

Finally, $h$ is the support function of a strictly convex closed plane
curve with radius of curvature $h''+h>0$. To see this directly, the curve
$X(\varphi)=(h+i h')e^{i\varphi}$ has derivative
$i(h+h'')e^{i\varphi}$, so its projection on $e^{i\psi}$ is uniquely
maximal at $\varphi=\psi$ modulo $2\pi$. Equation \eqref{eq:profile-ode}
is exactly $\kappa^{1/(2p-1)}=h$, where $\kappa$ denotes curvature.
Andrews classified these curves \cite[Theorem~1.5]{Andrews03}.
The number of nonconstant profiles on this branch also follows from
the Monge--Amp\`ere count of Luo and Shvydkoy
\cite[preprint p.~2, following Table~1]{LS17}, which completes the
count discussed in \cite[Proposition~5.1(ii)]{DaskSavin09}.
Indeed $g=G/\sqrt K$ solves $\det D^2g=|z|^\beta$ with
$\beta=2p-4$. The admissible integers in \cite{LS17} satisfy
$2<k<\sqrt{4+\beta}=\sqrt{2p}$. In particular the first nonconstant
mode appears precisely for $p>9/2$.
The zero-gradient and negative-orientation arguments above ensure
that the convex count, together with the one-dimensional solution,
exhausts the original problem.

For the curve formulation see also
\cite[Theorem~1.1 and proof of Lemma~2.10]{CS22}. In our
normalization $1/(2p-1)<1/3$. The least period of a nonconstant
solution increases strictly with its energy and ranges over
\[
             \frac{2\pi}{\sqrt{2p}}<\mathcal P<\pi .
\]
We give a direct proof in Lemma~\ref{lem:period}. A solution of period
$2\pi$ must have least period $2\pi/k$ for an integer $k$ in the
stated range. Each such value determines a unique energy and hence
a unique solution up to rotation. The constant $h=1$ gives $G=F$
and the stated radial solution.

For the other convex profiles, $S=A(DU)$ is smooth off zero and
homogeneous of degree one, hence Lipschitz. Differentiability at zero
would make $S$ linear. Since $\diver S=1$ and $S$ vanishes only at zero,
\eqref{geo:class} would give $S(x)=x/2$, forcing $U$ to be radial.
\end{proof}

\section{Tangents at a convex planar minimum}\label{sec:dual-tangents}
\subsection{The three possible behaviors}
The dual equation also controls solutions with no homogeneity
assumption. We first determine the possible rotation orbits of the
tangents. Section~\ref{sec:unique} then proves convergence to a single
element of the selected orbit.

\begin{theorem}[Trichotomy at an isolated minimum]\label{thm:dual-tangents}
Let $p>2$, $q=p/(p-1)$, and let $U$ be a convex weak solution of
$\Delta_p U=1$ in a neighborhood of $0\in\R^2$, with an isolated
minimum $U(0)=0$. Then $S=A(DU)$ is Lipschitz near zero, with
$|DS|\le\sqrt{p-1}$ almost everywhere there.
Exactly one of the following alternatives holds.
\begin{enumerate}
\item The tangent is $2^{-\alpha}|x|^q/q$ and $S$ is $C^1$ near
zero with $DS(0)=I_2/2$.
\item The tangent is $|x\cdot e|^q/q$ for a unit vector $e$ and
$S$ is differentiable at zero with $DS(0)=e\otimes e$.
The point $0$ is a Lebesgue point of $DS$, yet $DS$ fails
to have vanishing mean oscillation in every neighborhood of $0$.
\item $S$ is not differentiable at zero. Every sequence of rescalings
$r^{-q}U(r\,\cdot\,)$, $r\downarrow0$, has a subsequence converging
in $C^1_{\loc}$ to a rotation of one fixed nonradial strictly convex
profile in Theorem~\ref{thm:profiles}.
\end{enumerate}
\end{theorem}

The radial example works for every $p>2$. Examples of the third
alternative exist if and only if $p>9/2$, by Theorem~\ref{thm:profiles}
and the trichotomy. Section~\ref{sec:planartorsion} will show that every
noncircular ellipse realizes the second alternative for all $p>2$.
The trichotomy and uniqueness arguments below require no prior existence
result for this case.

\begin{lemma}[Local conjugacy]\label{lem:conjugacy}
Under the hypotheses of Theorem~\ref{thm:dual-tangents},
$|DS|\le\sqrt K$ off the minimum, $S$ is Lipschitz across it and
$D^2U$ is positive definite in a punctured neighborhood.
For $z$ near zero the local Legendre transform $V=U^*$ satisfies
\[
 V=F+G,\qquad F(z)=|z|^p/p,\qquad G(0)=0,\qquad DG(0)=0.
\]
The function $G$ is $C^1$, strictly convex, smooth away from zero,
and solves $\det D^2G=K|z|^{2p-4}$ in the Alexandrov sense.
\end{lemma}
\begin{proof}
Work on a small ball. Local regularity gives $U\in C^1$
\cite{DiB,To2}. Off zero, $DU\ne0$ by convexity and $U$ is smooth.
Put $B=D_z A(DU)$, $H=D^2U$. The matrix $B^{1/2}HB^{1/2}$ is positive
semidefinite of trace one, so its Frobenius norm is at most one.
Conjugating by $B^{1/2}$ gives $|DS|=|BH|\le\sqrt K$, since $B$ has
condition number $K$. Continuity gives the Lipschitz bound across zero.

We next show that $H>0$ off zero. Near a putative zero of its smallest eigenvalue
$\mu$, this eigenvalue is simple, since $\tr(BH)=1$. Write $\mathcal B(z)=D_zA(z)$ and
\[
 Lw=B:D^2w+D_z\mathcal B(DU)[Dw]:H .
\]
For a fixed unit vector $\xi$, differentiating $B:H=1$ twice gives
\[
 L U_{\xi\xi}
 =-2D_z\mathcal B(DU)[H\xi]:D^2 U_\xi
   -D_z^2\mathcal B(DU)[H\xi,H\xi]:H .
\]
All coefficients are locally bounded off zero, hence the absolute
value of the right side is at most $C(|H\xi|+|H\xi|^2)$.
At each point choose $\xi$ to be a minimizing eigenvector there,
holding it fixed in the differentiation. Since $\mu\le U_{\xi\xi}$
with equality there, their gradients agree and $D^2\mu\le D^2U_{\xi\xi}$
at that point. Since $H\xi=\mu\xi$, we obtain $L\mu\le C\mu$.
The strong minimum principle makes the zero set of $\mu$ open in the punctured ball.
If it were nonempty, $D^2U$ would have rank one throughout that punctured
ball, so the image of $DU$ would have area zero by the area formula
on compact annuli and a countable exhaustion. But $DU$ covers a neighborhood of zero
by interior minimization of $U(x)-z\cdot x$ for small $z$, a contradiction.

Define $V=U^*$ near $z=0$ by taking the supremum on that closed
ball. The Hessian bound $D^2U>0$ off zero and continuity of $DU$ give
strict convexity along every segment, including those through zero. The maximizer is unique and interior, and
$V\in C^1$ with $DV(0)=0$. Set $G=V-F$, $F(z)=|z|^p/p$.
As both eigenvalues of $B^{1/2}HB^{1/2}$ are strictly below one,
$D^2G=H^{-1}-B>0$ off zero. By the same calculation as in
\eqref{eq:profile-dual}, $G/\sqrt K$ is convex and solves
$\det D^2(G/\sqrt K)=|z|^{2p-4}$, also in the Alexandrov sense across
zero since the subgradient there is a singleton. Strict convexity of
$G$ follows along segments as for $U$, and yields $G(z)>0$ for $z\ne0$.
\end{proof}

\subsection{The Monge--Amp\`ere input}\label{sec:dual-input}
Here is the form of the results of Daskalopoulos and Savin
\cite[Theorems~1.1, 1.2 and 1.4]{DaskSavin09} used below.
Let $\beta>0$ and let $g$ be a convex Alexandrov solution of
$\det D^2g=|z|^\beta$ in the unit disk in $\R^2$,
normalized by $g(0)=0$ and $Dg(0)=0$. Then $g\in C^{2,\delta}$
near zero for some $\delta>0$. There are two possibilities.
\begin{enumerate}
\item $g(z)\asymp |z|^{2+\beta/2}$. Along a subsequence of every
sequence $t\downarrow0$, $t^{-2-\beta/2}g(t\,\cdot\,)$ converges
locally uniformly to a homogeneous solution of the same equation.
\item In suitable linear coordinates $\zeta_1,\zeta_2$, for some
$c_1,c_2,\delta_1>0$, one has
\begin{equation}\label{eq:ds-expansion}
 g(z)=c_1|\zeta_1|^{2+\beta}+c_2\zeta_2^2
       +O\!\left((|\zeta_1|^{2+\beta}+\zeta_2^2)^{1+\delta_1}\right).
\end{equation}
\end{enumerate}
No boundary normalization is required. In particular, comparability
to a radial power in the first case allows nonradial limits.

\begin{remark}[The error exponent in the section argument]
For $0<\beta<1$ the power function in the proof of
\cite[Proposition~3.3, preprint p.~13]{DaskSavin09} requires a
H\"older estimate. Here $\beta=2p-4$, so the adjustment applies
exactly when $2<p<5/2$. In the notation of that proof let $B_*>1$ be the
initial eccentricity parameter (denoted there by $b$), and let $t$
denote section height. After absorbing a scalar factor in the
normalized density, its variable part has the form
\[
 f_t(x)=|v_t x_1+\varepsilon_t w_t x_2|^\beta,\qquad
 |v_t|=1,\quad 0<c\le |w_t|\le C,\quad
 \varepsilon_t=B_*^{-2}t^{\beta/[2(2+\beta)]}.
\]
Indeed, divide the vector in that proof by the length of its first
column and use the bounds in \cite[(3.14)]{DaskSavin09}.
On the bounded normalized sections the reverse triangle inequality
and the modulus of $s\mapsto s^\beta$ give, with $\nu=\min(1,\beta)$,
\[
 \big\|f_t-|x_1|^\beta\big\|_\infty
 \le C\varepsilon_t^\nu
 =C B_*^{-2\nu}t^{\beta\nu/[2(2+\beta)]}.
\]
On a fixed short vertical segment in the normalized sections,
$f_t(0,x_2)=\varepsilon_t^\beta|w_t x_2|^\beta$.
Thus for $\beta<1$ the power loss cannot be removed.
The hypothesis in \cite[Lemma~3.1]{DaskSavin09} requires the eighth root of the
density error to be at most the section tolerance. Choose the induction
exponent $\delta_*>0$ below both the improvement exponent of that lemma
and $\beta\nu/[16(2+\beta)]$. Then at heights $t=t_1t_0^j$ with
$0<t_0<1$, the eighth root is bounded by
\[
 C B_*^{-\nu/4} t_1^{\beta\nu/[16(2+\beta)]}\,t_0^{j\delta_*}.
\]
Increasing the threshold for $B_*$ makes this prefactor as small as needed at the initial
step and hence at all later steps. The section improvements still
sum geometrically. We use only a positive exponent in
\eqref{eq:ds-expansion}.
\end{remark}

\subsection{Passage to primal limits}
\begin{proof}[Proof of Theorem~\ref{thm:dual-tangents}]
Use Lemma~\ref{lem:conjugacy} and set $\beta=2p-4>0$.
On a sufficiently small dual disk of radius $s$, the normalization
$g(z)=s^{-p}G(sz)/\sqrt K$ gives $g(0)=0$, $Dg(0)=0$ and
\[
 \det D^2g(z)=\frac{s^{4-2p}}{K}\det D^2G(sz)
             =|z|^{2p-4} \qquad (z\in B_1).
\]
Since $2+\beta/2=p$ and $2+\beta=2K$, Section~\ref{sec:dual-input}
gives $G\in C^{2,\delta}$ near zero and either
\begin{align}
 &G(z)\asymp |z|^p,\quad
   \text{with subsequential $p$-homogeneous limits of }t^{-p}G(tz),
       \label{eq:dual-comparable}\\
 &G(z)\asymp |z_1|^{2K}+z_2^2
       \quad\text{in suitable orthonormal coordinates}.
       \label{eq:dual-degenerate}
\end{align}
For \eqref{eq:dual-degenerate} take the second axis normal to the
kernel of $\zeta_2$ in \eqref{eq:ds-expansion}. The first linear form
is then $\ell_1 z_1+\ell_2 z_2$, $\ell_1\ne0$, and near zero
\[
 |\ell_1 z_1+\ell_2 z_2|^{2K}+z_2^2\asymp |z_1|^{2K}+z_2^2
\]
by the triangle inequality in both directions and $2K>2$.

At $r=t^K$ we have $r^q=t^p$. Local conjugacy gives
\begin{equation}\label{eq:scaled-duality}
 U_r(x)=\sup_{|tz|<s}\{x\cdot z-F(z)-t^{-p}G(tz)\}
\end{equation}
on each fixed compact set of $x$ for sufficiently small $t$, since
$DU(rx)\to0$ there uniformly. For bounded
primal arguments the maximizing dual variables stay bounded uniformly
by $G\ge0$ and superlinear growth of $F$. Thus in
\eqref{eq:dual-comparable} each limit equals $(F+G_\infty)^*$ for a
convex $p$-homogeneous limit $G_\infty$ of the rescaled dual functions.
The rescalings are precompact in $C^1_{\loc}$ by the Lipschitz bound
for $S$ and H\"older continuity of $A^{-1}$. Hence limits solve the
same equation and are positive off zero, by comparability to $|x|^q$.

\sub{Anisotropic growth}
In \eqref{eq:dual-degenerate} the limiting supremum is restricted to
$z_2=0$, since the cost grows at least as $c t^{2-p}z_2^2$, whereas
$t^{-p}G(tz_1,0)\to0$ locally uniformly. Taking bounded maximizing
sequences for the upper bound and testing on the line for the lower
bound gives the unique limit $|x_1|^q/q$. This yields
$S(x)=x_1 e_1+o(|x|)$. Off $\{x_1=0\}$ the rescaled stresses converge
in $C^1_{\loc}$ by uniform ellipticity and interior estimates.
The bound $|DS|\le\sqrt K$ then gives the Lebesgue point assertion by
dominated convergence on $B_1$. Failure of local VMO follows from
Theorem~\ref{geo:main}, since the critical point is isolated.

\sub{Comparable growth and connectedness}
In \eqref{eq:dual-comparable} restrict the rescalings to $\overline B_1$,
which determines every homogeneous limit. For each small $\rho>0$ the
$C^1(\overline B_1)$ closure of $\{U_r:0<r<\rho\}$ is compact and
connected by precompactness and continuity in $r$. Their nested
intersection, the set of subsequential limits, is therefore connected.
Theorem~\ref{thm:profiles} places this set in finitely many disjoint
compact rotation orbits. Thus either all limits are radial, or all
are rotations of a single nonradial solution. In the first case
$S(x)=x/2+o(|x|)$ and uniform ellipticity on rescaled annuli gives
$DS(x)\to I_2/2$. In the second case any derivative would give a
linear stress for a nonradial profile, which is impossible.

This proves the three mutually exclusive alternatives.
\end{proof}

\subsection{Uniqueness of the tangent}\label{sec:unique}
The remaining question is whether different sequences of scales can
select different rotations of the same profile. We rule this out by
linearizing the dual equation. For a related spectral argument
giving convergence to a single rotation at infinity for translating
surfaces, see Choi, Choi and Kim \cite[Theorem~3.2]{CCK24}.

\begin{corollary}[Uniqueness and rate of convergence]\label{thm:unique}
Under the hypotheses of Theorem~\ref{thm:dual-tangents} the rescalings
$r^{-q}U(r\,\cdot\,)$ converge in $C^1_{\loc}$ to a single profile.
In the third alternative, and in the first when $\sqrt{2p}$ is not
an integer, there exists $\varepsilon>0$ such that
$\|U_r-U_0\|_{C^j(\mathcal K)}=O_{\mathcal K,j}(r^\varepsilon)$
for every compact annulus $\mathcal K\subset\R^2\setminus\{0\}$
and each integer $j\ge0$.
\end{corollary}

\begin{lemma}[The linearized equation]\label{lem:linear}
Let $H=\rho^p h(\theta)^p/p$, with $h$ a positive $2\pi$-periodic
solution of \eqref{eq:profile-ode}. Assume that $h$ is nonconstant or
$\sqrt{2p}\notin\mathbb Z$. There exists $\delta>0$, the same for
all rotations of $H$, such that the only solutions on the punctured
plane of
\begin{equation}\label{unique:lin}
 \diver\big((\cof D^2H)DW\big)=0,\qquad
 |W|\le C\rho^p\exp(\delta|\log\rho|)
\end{equation}
are multiples of $\partial_\theta H$.
\end{lemma}
\begin{proof}
Write
$\cof D^2H=\rho^{p-2}C(\theta)$ in the polar frame.
Here $C_{22}=Kh^p$, $C_{12}=-Kh^{p-1}h'$ and $\det C=K$.
Thus $C_{12}+C_{22}h'/h=0$. The coordinate
$s=\log\rho+\log h(\theta)$ eliminates the mixed term. The remaining
radial coefficient is $C_{11}-C_{12}^2/C_{22}=h^{-p}$.
With the radial weight $\rho^{p-2}$ and on any compact subcylinder,
the Dirichlet integral therefore becomes
\[
 \int e^{(p-2)s}\left(h^{2-2p}W_s^2+Kh^2 W_\theta^2\right)\,ds\,d\theta .
\]
Expand in the periodic Sturm--Liouville basis
$-(Kh^2\phi')'=\lambda h^{2-2p}\phi$ in $L^2(h^{2-2p}\,d\theta)$.
Each coefficient solves $w''+(p-2)w'-\lambda w=0$.
The roots are distinct and real since $\lambda\ge0$ and $p>2$.
The bound in \eqref{unique:lin} gives $w(s)=O(e^{ps+\delta|s|})$
because $h$ is bounded above and away from zero. By discreteness
choose $\delta$ so the only possible root in $[p-\delta,p+\delta]$
is $p$. This choice works throughout the rotation orbit. Growth at both
ends of the cylinder forces $W=e^{ps}\phi$ with $\lambda=2pK$,
or $W=0$. Putting $\psi=h\phi$ and using \eqref{eq:profile-ode} gives
\[
 \psi''+\big(1+(2p-1)h^{-2p}\big)\psi=0 .
\]
For nonconstant $h$ the periodic kernel is spanned by $h'$.
This follows from \cite[Lemma~7.3]{Andrews03} and
\cite[(1.9), Proposition~2.2(4)]{CS22}, or directly from
Lemma~\ref{lem:period} below. Since $e^{ps}h'/h=\partial_\theta H$,
this gives the assertion. For $h=1$ the equation is
$\psi''+2p\psi=0$. Its periodic kernel is zero in the nonresonant
case. At $\sqrt{2p}=m\in\mathbb Z$ the modes $\cos m\theta$ and
$\sin m\theta$ explain the restriction on the power rate.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{thm:unique}]
Only \eqref{eq:dual-comparable} needs consideration. If all limits
are radial and $\sqrt{2p}$ is an integer, uniqueness is already known.
Otherwise every limit of $t^{-p}G(t\,\cdot\,)$ lies in one rotation orbit
$\mathcal O$ of profiles $H=\rho^p h(\theta)^p/p$, by conjugacy and
Theorem~\ref{thm:dual-tangents}. Convergence along subsequences is smooth
on compact annuli. Indeed the primal limits have nonzero gradient and
positive definite Hessian there, so the primal convergence is smooth
by uniform ellipticity. Inverting the gradient maps gives the assertion
on the dual side, since each limiting gradient is a diffeomorphism of
the punctured plane.

\sub{Decay of the distance to the orbit}
Let $G_j(z)=e^{pj}G(e^{-j}z)$ for integers $j\ge j_0$ large enough.
On $\mathcal D=\{e^{-1}\le |z|\le e\}$ choose $H_j\in\mathcal O$
minimizing $d_j=\|G_j-H_j\|_{C^0(\mathcal D)}$. Such a minimizer
exists by compactness, and $d_j\to0$ since every limit lies in
$\mathcal O$. Comparison on the unit circle using $G_{j+1}(z)=e^pG_j(e^{-1}z)$ gives
\[
 \|H_{j+1}-H_j\|_{C^0(\mathbb S^1)}\le d_{j+1}+e^p d_j .
\]
Fix $\delta>0$ from Lemma~\ref{lem:linear}. Suppose
$e^{\delta j}d_j$ is unbounded. Take $m_i$ with
$e^{\delta m_i}d_{m_i}\to\infty$ and maximize
$d_j e^{-\delta|j-m_i|}$ at $j=j_i$. Comparison with $j=m_i$
and the triangle inequality for the exponential weight give
\[
 e^{\delta j_i}d_{j_i}\ge e^{\delta m_i}d_{m_i},\qquad
 d_{j_i+\ell}\le e^{\delta|\ell|}d_{j_i}\quad(j_i+\ell\ge j_0).
\]
Thus $j_i\to\infty$ and $d_{j_i}>0$ for large $i$.
Sum consecutive profile differences on the unit circle between
$j_i$ and $j_i+\ell$. The geometric sum is at most
$C_\delta e^{\delta|\ell|}d_{j_i}$, in either direction.
Since $G_{j_i}(e^{-\ell}z)=e^{-p\ell}G_{j_i+\ell}(z)$, homogeneity
of the profiles gives, for $W_i=(G_{j_i}-H_{j_i})/d_{j_i}$,
\[
 |W_i(z)|\le C_\delta |z|^p e^{\delta|\ell|}
                 \qquad (z\in e^{-\ell}\mathcal D,\ \ell\in\mathbb Z,\ j_i+\ell\ge j_0).
\]
Pass to a subsequence with $G_{j_i},H_{j_i}\to H$ smoothly on compact
annuli. The two limits agree there by homogeneity and agreement on
$\mathcal D$. Subtracting the determinant equations uses the exact
identity
\[
 \det X-\det Y=\cof\!\left(\frac{X+Y}{2}\right):(X-Y)
 \qquad(X,Y\in\R^{2\times2}).
\]
Since Hessian cofactors have divergence-free rows, $W_i$ solves
the equation in \eqref{unique:lin} with $H$ replaced by
$(G_{j_i}+H_{j_i})/2$. This equation is uniformly elliptic on each
fixed compact annulus for all large $i$. Applying interior estimates
on slightly larger annuli gives a locally smooth subsequential limit
$W$ satisfying both parts of \eqref{unique:lin}. In particular
$\|W\|_{C^0(\mathcal D)}=1$ since convergence holds on the entire
closed annulus. Lemma~\ref{lem:linear} gives $W=c\partial_\theta H$.
Taylor expansion on the closed annulus gives
\[
 \frac{H_{j_i}(\rho,\theta+c d_{j_i})-H_{j_i}(\rho,\theta)}
      {d_{j_i}}\longrightarrow c\partial_\theta H=W
 \quad\text{uniformly on }\mathcal D .
\]
Thus this rotated competitor in $\mathcal O$ approximates $G_{j_i}$
with error $o(d_{j_i})$, contradicting minimality.

It follows that $d_j=O(e^{-\delta j})$. The profiles $H_j$ converge
at the same rate by summation. Writing $t=e^{-j}\lambda$,
$e^{-1}\le\lambda\le1$, and rescaling a fixed enlarged annulus gives
$t^{-p}G(t\,\cdot\,)=H_\infty+O(t^\delta)$ on every compact annulus
for all small $t$. Interior estimates for the same difference equation
give this rate in each $C^m$ norm. Local inversion and conjugacy at
$r=t^K$ give the rate $O(r^{\delta/K})$ for the primal rescalings
on compact annuli. Precompactness in $C^1_{\loc}$ through zero completes
the proof.
\end{proof}

\sub{A consequence for the dual equation}
Under two-sided power growth, the subsequential limits
in \cite[Theorem~1.4]{DaskSavin09} coincide in fixed coordinates.

\begin{corollary}[Uniqueness of the planar Monge--Amp\`ere blow-up]\label{cor:dualunique}
Let $\beta>0$, $p=2+\beta/2$, and let $g$ be a convex Alexandrov
solution of $\det D^2g=|z|^\beta$ near $0\in\R^2$. Suppose
$g(0)=0$, $Dg(0)=0$ and $c|z|^p\le g(z)\le C|z|^p$ near zero
for some $0<c\le C$. Then $g_t(z)=t^{-p}g(tz)$ converges as
$t\downarrow0$ in $C^1_{\loc}(\R^2)$ and smoothly off zero to a
single $p$-homogeneous solution $g_0$ of the same equation.
If $g_0$ is nonradial or $\sqrt{4+\beta}\notin\mathbb Z$, then
for some $\delta>0$ and every compact annulus
$\mathcal K\subset\R^2\setminus\{0\}$,
\[
 \|g_t-g_0\|_{C^j(\mathcal K)}=O_{\mathcal K,j}(t^\delta)
 \qquad (j=0,1,\ldots).
\]
\end{corollary}
\begin{proof}
Put $K=p-1$, $F(z)=|z|^p/p$, $G=\sqrt K\,g$ and $V=F+G$.
By \cite[Theorem~1.1]{DaskSavin09}, $g$ is $C^2$ on a small
closed disk $\overline B_s$ about zero. Off zero the matrices
$B=D^2F$ and $C_1=D^2G$ are positive definite with equal determinant
$K|z|^{2p-4}$. Set
\[
 U(x)=\max_{z\in\overline B_s}\{x\cdot z-V(z)\}.
\]
Strict convexity of $V$ gives a unique maximizer, continuous in $x$.
It is zero at $x=0$ and interior for small $x$, so $U$ is $C^1$
there with $DU(x)=z$ and $x=DV(z)$. In particular $U^*=V$ locally,
since $DV(z)\to0$ as $z\to0$. The bounds $V(z)\asymp |z|^p$ give
$U(x)\asymp |x|^q$ near zero, where $q=p/K$. For $x\ne0$ small,
\[
 \Delta_p U=\tr\big(B(B+C_1)^{-1}\big)
 =1+\frac{\det B-\det C_1}{\det(B+C_1)}=1 .
\]
Continuity of the flux makes the boundary term on a shrinking
circle tend to zero, so the equation holds weakly across zero.

Corollary~\ref{thm:unique} gives a unique tangent $U_0$, positive
off zero by the growth bounds. By Theorem~\ref{thm:profiles} it has
positive definite Hessian there. At $r=t^K$ the local conjugacy reads
\[
 F+\sqrt K\,g_t=(U_r)^*,\qquad U_r(x)=r^{-q}U(rx),
\]
on every fixed bounded dual set for sufficiently small $t$, since
$r^q=t^p$. On compact annuli $U_r\to U_0$ smoothly by uniform
ellipticity. The map $DU_0$ is a diffeomorphism of the punctured
plane, so inversion on slightly larger compact annuli and the
conjugacy formula give smooth convergence to
$g_0=(U_0^*-F)/\sqrt K$. The uniform bounds
$g_t(z)\le C|z|^p$ and $|Dg_t(z)|\le C'|z|^{p-1}$, the latter by
convexity, give $C^1$ convergence through zero. The limit is
$p$-homogeneous and solves the equation off zero by smooth convergence.
Its subgradient at zero is a singleton, so the equation holds there
in the Alexandrov sense as well.

Radiality of $g_0$ is equivalent to radiality of $U_0$, and
$4+\beta=2p$. In the stated cases the inverse function theorem on
compact annuli preserves the $O(r^\varepsilon)$ estimates of
Corollary~\ref{thm:unique} in each derivative order, using the
estimates for $U_r$ up to one order higher. Thus one may take
$\delta=K\varepsilon$.
\end{proof}

\subsection{The rank-one tangent and the first correction}\label{sec:rankone}
We now return to the second alternative of Theorem~\ref{thm:dual-tangents}.
In the orthonormal coordinates chosen in \eqref{eq:dual-degenerate}
take $e=e_1$. With $G=U^*-F$ from Lemma~\ref{lem:conjugacy},
\eqref{eq:ds-expansion} and the exponent adjustment in
Section~\ref{sec:dual-input} give locally uniformly
\begin{equation}\label{eq:rank-one-dual}
 G_t(\xi,\eta):=t^{-2K}G(t\xi,t^K\eta)
       \longrightarrow a|\xi|^{2K}+b\eta^2,\qquad
 a,b>0,\quad 4(2K-1)ab=1.
\end{equation}
Indeed, $t^{-1}\zeta_1(t\xi,t^K\eta)=\ell_1\xi+t^{K-1}\ell_2\eta$
in the notation of \eqref{eq:ds-expansion}, while
$t^{-K}\zeta_2(t\xi,t^K\eta)$ is a fixed multiple of $\eta$.
The remainder divided by $t^{2K}$ is $O(t^{2K\delta_1})$ on bounded
sets. To see the product relation, pass to the limit in the
Monge--Amp\`ere measures of $G_t$, whose densities equal
\[
 K(\xi^2+t^{2K-2}\eta^2)^{p-2}.
\]
The determinant of the limit Hessian is
$4K(2K-1)ab|\xi|^{2K-2}$, giving the asserted identity.
Setting $\xi=0$ gives $G_{22}(0)=2b$, whereas $G_{11}(0)=0$ by
axial growth of order $2K>2$. Convexity forces $G_{12}(0)=0$.
Consequently
\begin{equation}\label{eq:dual-hessian}
 D^2G(0)=2b\,e_2\otimes e_2.
\end{equation}
The derivative of the stress nearby depends on the direction of the
dual variable $z=DU(x)$.

\begin{remark}[Cluster set of the stress derivative]
In the rank-one case the cluster set of $DS(x)$ as $x\to0$, $x\ne0$,
is the entire segment
\[
 \left\{(e+\tau e^\perp)\otimes e:
      |\tau|\le\frac{p-2}{2\sqrt{p-1}}\right\}.
\]
Indeed for $z=DU(x)\ne0$, let $C=D^2G(z)$ and $B=D^2F(z)$.
Using $\det C=\det B$ and the linearity of the planar cofactor gives
\begin{equation}\label{eq:cofactor}
 DS=B(B+C)^{-1}
   =\frac{(\det B)I_2+B\cof C}
           {2\det B+\tr(B\cof C)}.
\end{equation}
By \eqref{eq:dual-hessian} and $G\in C^2$, $\cof C$
tends to a positive multiple of $e\otimes e$. Along $z/|z|\to\xi$,
division by $|z|^{p-2}$ gives the stated matrix with
$\tau=(p-2)(\xi\cdot e)(\xi\cdot e^\perp)/(1+(p-2)(\xi\cdot e)^2)$.
Every direction occurs since $DU$ maps onto a neighborhood of zero.
The maximum of $|\tau|$ occurs at $(\xi\cdot e)^2=1/p$.
\end{remark}

\begin{remark}[The second term in the rank-one case]
With the coordinates of \eqref{eq:dual-degenerate} one has, for some $a>0$,
\[
 U(x)=\frac{|x_1|^q}{q}
         +a\big((2p-3)x_2^2-x_1^2\big)+o(|x|^2).
\]
To see this, put $r=t^K$ and in \eqref{eq:scaled-duality} write
$z=(\xi,t^{K-1}\eta)$, so the unscaled dual variable is
$(t\xi,t^K\eta)$. On bounded sets of $x$ the maximizing $\xi,\eta$
are bounded. In fact \eqref{eq:dual-degenerate} bounds the objective
above by
\[
 x_1\xi-|\xi|^p/p+t^{p-2}(x_2\eta-c\eta^2),
\]
whereas testing at $\xi_*=\operatorname{sgn}(x_1)|x_1|^\alpha$,
$\eta=0$ gives at least $|x_1|^q/q-Ct^{p-2}$. These bounds also imply
$\xi-\xi_*=o(1)$ uniformly by strict convexity. On bounded sets the
objective, by \eqref{eq:rank-one-dual}, equals
\[
 x_1\xi-|\xi|^p/p+
 t^{p-2}\big(x_2\eta-a|\xi|^{2K}-b\eta^2+o(1)\big)
\]
since $F(\xi,t^{K-1}\eta)-F(\xi,0)=O(t^{2K-2})$.
Bounding the first term by its maximum and testing at
$(\xi_*,x_2/(2b))$ gives the correction
$t^{p-2}(x_2^2/(4b)-a x_1^2+o(1))$. Now $r^qt^{p-2}=r^2$.

The same optimization gives a second term for the stress. With
$e_1,e_2$ as above,
\begin{equation}\label{stress:second}
 S(x)=x_1e_1+
 2a|x_1|^{1-\alpha}\big(-Kx_1e_1+(2K-1)x_2e_2\big)
 +o(|x|^{2-\alpha}).
\end{equation}
We verify this without differentiating an asymptotic formula.
For the functions $G_t$ of \eqref{eq:rank-one-dual}, convexity and local uniform
convergence to $a|\xi|^{2K}+b\eta^2$ imply convergence of the gradients
locally uniformly, by bounding derivatives between forward and backward
difference quotients. The maximizing variables at $t^Kx$ satisfy
$\xi\to\xi_*$ and $\eta\to x_2/(2b)$ uniformly for bounded $x$.
For the second convergence use the strictly quadratic loss
$b(\eta-x_2/(2b))^2$ in the correction term. At the maximizer the identities
\[
 S_1(t^Kx)=t^Kx_1-t^{2K-1}\partial_\xi G_t(\xi,\eta),\qquad
 S_2(t^Kx)=t^{2K-1}(\xi^2+t^{2K-2}\eta^2)^{(K-1)/2}\eta
\]
follow from $t^Kx=DF(z)+DG(z)$ and $S(t^Kx)=DF(z)$,
where here $z=(t\xi,t^K\eta)$.
Passing to the limit proves \eqref{stress:second}. Thus the error
in the linear approximation has exact order $|x|^{2-\alpha}$ along
the first coordinate axis, even though $DS$ is discontinuous at zero.
\end{remark}

\section{Planar torsion at its maximum}\label{sec:planartorsion}
\subsection{Interior levels and directional derivatives}
Let $u$ be the torsion solution from Theorem~\ref{thm:ellipse-tangent}.
In dimension two, $p>2$ gives continuity up to the boundary by zero
extension and Sobolev embedding. Put $M=\max u>0$, using comparison
with torsion on interior balls. Power concavity \cite{Saka87} puts
every critical point at height $M$ and makes each $D_s=\{u>s\}$,
$0<s<M$, convex. These domains are compactly contained in $\Omega$
and have smooth boundary, by interior gradient regularity
\cite{DiB,To2} and local uniform ellipticity near each such level.

Apply \cite[Theorem~1.1]{BMS23} to $u-M/4$ on $D_{M/4}$. The shifted
solution is positive, $C^1$ up to the boundary and quasi-concave
there. The theorem requires only convexity of the domain, so it
gives uniqueness of the maximum before we know the curvature of
any level. Translate the maximum to zero and put $U=M-u$. Along every
ray from zero, $U$ is nondecreasing by power concavity.

\begin{lemma}[Regular levels of directional derivatives]\label{lem:direction}
Let $\xi$ be a unit vector and set $v=\partial_\xi U$. Suppose that
for some $0<s<M$ and $c\in\R$ each of $\{v>c\}$ and $\{v<c\}$
on $\partial D_s$ is a nonempty connected arc. Then the corresponding
open sets in $D_s$ are connected and $Dv(x)\ne0$ at every
$x\in D_s\setminus\{0\}$ with $v(x)=c$.
\end{lemma}
\begin{proof}
Write $D=D_s$. Off zero,
$\diver(D_z A(DU)Dv)=0$ with locally uniformly elliptic coefficients.
Each component of $\{v>c\}$ in $D$ must reach a boundary
point with $v>c$. Otherwise its maximum on the closure occurs inside
$D$ and is strictly greater than $c$. The strong maximum principle rules out such a point off the
origin, since $v$ is nonconstant on the connected punctured domain. If the component contains the origin,
then $c<0$ and the ray from zero along $\xi$ reaches $\partial D$
within $\{v>c\}$, since $v\ge0$ on this ray. Finally any two components
reaching the open boundary arc agree, by continuity and a thin interior
collar along the compact subarc joining the two boundary points.
Replacing $\xi$ by $-\xi$ proves the assertion for the lower set.

Suppose $x\in D\setminus\{0\}$ satisfies $Dv(x)=0$ and $v(x)=c$.
The function $v$ is analytic away from zero by analytic elliptic
regularity for $U$ \cite{Morrey58}. It is nonconstant by its boundary
values. The first nonzero Taylor term of $v-c$ at $x$ is homogeneous
of degree at least two and harmonic for the frozen elliptic matrix.
After a linear change this is a planar harmonic polynomial. In
particular there are four rays in cyclic order from $x$, alternately
in the positive and negative sets of $v-c$ for small positive distances.

This is incompatible with connectedness of both sign sets. Join the
two short positive radial segments by a simple polygonal arc in
$\{v>c\}$. Stop at its first meeting with the second segment and
retain the subarc from its last previous meeting with the first.
Together with the two radial pieces back to $x$ it forms a Jordan
curve on which $v\ge c$. The two negative
rays start on opposite sides and cannot be joined in $\{v<c\}$.
\end{proof}

\subsection{Curvature, convexity and symmetry}
\begin{proof}[Proof of Theorem~\ref{thm:ellipse-tangent}]
On $\partial D_s$ one has $v=|DU|\nu\cdot\xi$, where $\nu$ is the
outer unit normal. For $c=0$ the two arcs required in
Lemma~\ref{lem:direction} exist on $\partial D_{M/4}$ for every
$\xi$. Indeed, as one travels once around the smooth boundary of a
convex planar domain, the normal angle is nondecreasing and increases
by $2\pi$. The preimages of the two open semicircles are connected,
even when the boundary contains flat arcs.

\sub{Curvature of the inner level}
Set $D=D_{M/2}$ and $w=(u-M/4)^{1-1/p}$ on $D_{M/4}$.
Sakaguchi's theorem applied to the shifted torsion solution gives
$D^2w\le0$ off the maximum. If $\tau$ is a unit tangent to $\partial D$
at $x$, the outward curvature is
\begin{equation}\label{eq:curvature}
 \kappa(x)=\langle D_\tau\nu,\tau\rangle
          =-\frac{D^2w(x)[\tau,\tau]}{|Dw(x)|}\ge0,
 \qquad \nu=-Dw/|Dw|.
\end{equation}
Equality would force $D^2w(x)\tau=0$ by negative semidefiniteness.
Since $Du(x)\cdot\tau=0$, the chain rule gives $D^2U(x)\tau=0$ as
well. But $x$ is a zero of $\partial_\tau U$ in $D_{M/4}$, and
Lemma~\ref{lem:direction} with the fixed direction $\xi=\tau$
excludes a singular zero there. This proves $\kappa>0$.
One can also infer strict positivity in \eqref{eq:curvature} from
concavity and the full rank of the transformed Hessian established in
\cite[proof of Corollary~1.5, pp.~78--80]{BMS23}.

\sub{Nonsingularity near the maximum}
The normal angle now gives a smooth global parameter on $\partial D$.
If $\phi$ denotes the normal angle and $\phi_\xi$ the
direction of $\xi$, then the boundary function is
$g(\phi)\cos(\phi-\phi_\xi)$ with $g=|DU|$ smooth and $\min g>0$. At each zero the
absolute derivative is at least $\min g$. A uniform bound on the
second derivative therefore gives two monotonicity intervals of
fixed width, one around each zero. Off these intervals the absolute
value has a fixed positive lower bound. Thus the two arcs in
Lemma~\ref{lem:direction} are nonempty and connected for every
$|c|<c_0$ with one $c_0>0$ independent of $\xi$.

If $x\in D\setminus\{0\}$ with $|DU(x)|<c_0$ had a singular
Hessian, choose a unit vector $\xi$ in its kernel. Then
$Dv(x)=D^2U(x)\xi=0$ and $|v(x)|<c_0$, contrary to
Lemma~\ref{lem:direction} at $c=v(x)$. By continuity of $DU$ the
Hessian is therefore nonsingular on a punctured ball about zero.
To obtain positive definiteness at one point, minimize $U(x)-z\cdot x$
on the closed ball for a sufficiently small nonzero $z$. The minimizer
is interior and distinct from zero. Continuity and connectedness give
positive definiteness throughout the punctured ball. Continuity of
$DU$ gives convexity across zero.

\sub{Classification and symmetry}
Theorem~\ref{thm:dual-tangents} gives the local Lipschitz bound for
$\A=-S$, and Corollary~\ref{thm:unique} gives $U_r\to U_0$ for every
$p>2$. When $2<p\le9/2$, both possible tangent stresses are linear.
For a centrally symmetric domain, uniqueness of the solution and of
its maximum gives $U(-x)=U(x)$ and hence $U_0(-x)=U_0(x)$.
A nonradial strictly convex tangent must then have even $k$.
For $p\le8$ no even $k\ge4$ satisfies $k<\sqrt{2p}$.

For sharpness take the sublevel domains of Theorem~\ref{thm:profiles}
with $k=3$ for $p>9/2$ and $k=4$ for $p>8$. The latter example also
has perpendicular axes of reflection. Indeed, uniqueness for
\eqref{eq:profile-ode} makes $h$ even about any extremum, and
conjugacy preserves this reflection. Composing it with a half-turn
gives the perpendicular reflection.

\sub{The ellipse}
In principal coordinates let $a_1>a_2$ be the semiaxes.
Then $\partial_\theta U=x_2\partial_1u-x_1\partial_2u$
is positive in the first quadrant by the proof of
Theorem~\ref{thm:ellipsoids}. Thus $U_0$ is nondecreasing in angle on
$[0,\pi/2]$. A nonradial strictly convex profile would have even $k\ge4$
and hence a full period in this interval, contradicting monotonicity.
The radial case of Theorem~\ref{thm:dual-tangents} would make
$D\A$ continuous through zero, contradicting
\eqref{eq:ellipsoid-gap}. In the one-dimensional case the coordinate
reflections force $e$ to lie on an axis, and monotonicity selects
$e=e_2$ up to sign. The Lebesgue point assertion of
Theorem~\ref{thm:dual-tangents} and boundedness of $D\A$ give
\eqref{eq:ellipse-tangent}. Theorem~\ref{thm:ellipsoids} gives the
failure of VMO. This realizes the second alternative of
Theorem~\ref{thm:dual-tangents} for every $p>2$. More generally, for
any solution in that alternative, small positive sublevels of $U$
give smooth strictly convex torsion domains with this tangent. Indeed
$D^2U>0$ and $DU\ne0$ on their boundaries, and $s-U$ is the torsion
function on the component of $\{U<s\}$ containing zero.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:rotations}]
The rotation fixes the unique maximum, and hence it preserves the
unique tangent. A rotation by $2\pi/m$ with $m\ge3$ preserves no
line, excluding the one-dimensional tangent. If a nonradial strictly
convex profile has least period $2\pi/k$, then $m$ divides $k$.
The inequalities $m\le k<\sqrt{2p}$ are impossible for $p\le m^2/2$.
The radial case of Theorem~\ref{thm:dual-tangents} gives the $C^1$
conclusion. For $p>m^2/2$, let $U$ be the profile with $k=m$ in
Theorem~\ref{thm:profiles}. Its sublevel set $\{U<1\}$ has the
required symmetry, and $1-U$ is the torsion function there.
\end{proof}

\begin{remark}[Shear stress in an elliptical tube]
Consider a steady fully developed axial flow with no slip and
power-law shear stress $\tau=\mu |Du|^{p-2}Du$, where $u$ is the axial
velocity and $\mu>0$. For a constant pressure drop per unit length
$g>0$ the balance equation is $-\diver\tau=g$ on the cross-section.
The velocity $(\mu/g)^{1/(p-1)}u$ therefore solves the normalized
torsion problem, with stress $\tau/g$.

Let the horizontal and vertical semiaxes be $a>b>0$. For a Newtonian
fluid the normalized shear field is
\[
 -\frac{1}{a^2+b^2}\big(b^2x_1,a^2x_2\big).
\]
Indeed this is the gradient of the quadratic torsion solution.
The same linear field, up to the pressure sign convention, is used
for power-law flow in \cite[(88)--(90)]{GMP25}.
For a shear-thickening power law of index $p-1>1$,
Theorem~\ref{thm:ellipse-tangent} gives
$\tau(x)/g=-x_2e_2+o(|x|)$ near the center. Thus the Newtonian
field already differs at first order there. Proposition~\ref{prop:layers}
gives a further local test for numerical approximations on the scale
$d^{p-1}$ at distance $d$ along the long axis. This comparison concerns
the local shear field alone.
\end{remark}

\subsection{The scales responsible for the loss of VMO}
We identify the oscillation on moving balls in the rank-one case.
In an ellipse we exchange the preceding coordinate axes, so $e_1$
points along the short axis and $e_2$ along the long axis. Reflection
symmetry then puts every center $x_t$ below on the long axis, since
$F+G=U^*$ is even in the first coordinate.

\begin{proposition}[Stress on displaced balls]\label{prop:layers}
In the second alternative of Theorem~\ref{thm:dual-tangents}, choose
coordinates in which $DS(0)=e_1\otimes e_1$, $S=A(DU)$.
With the notation of
Lemma~\ref{lem:conjugacy} and Section~\ref{sec:rankone}, write
$D^2G(0)=2b\,e_2\otimes e_2$,
$b>0$. Put $x_t=D(F+G)(0,t)$, so $x_t=2bt e_2+o(t)$. Then
\begin{equation}\label{lay:profile}
 t^{-K}S(x_t+t^K X)\ \longrightarrow\
 \left(X_1,(1+\chi^2)^{(K-1)/2}\right)
 \quad\text{in }C^1_{\loc}(\R^2)
\end{equation}
as $t\downarrow0$, where $\chi=\chi(X_1)$ is uniquely determined by
$\chi(1+\chi^2)^{(K-1)/2}=X_1$.

In particular, with $\tau(X_1)=(K-1)\chi(X_1)/(1+K\chi(X_1)^2)$,
\begin{align*}
 \lim_{t\downarrow0}\osc(DS;B_{t^K}(x_t))^2
  &=\av_{B_1}\tau(X_1)^2\,dX>0,\\
 \lim_{t\downarrow0}\osc(\sk DS;B_{t^K}(x_t))^2
  &=\frac12\av_{B_1}\tau(X_1)^2\,dX.
\end{align*}
Both limits depend only on $p$.
\end{proposition}
\begin{proof}
Set $y=x_t+t^K X$ and $z=DU(y)$ with $X$ in a fixed bounded
set. For each compact set of $X$ the points $y$ avoid the origin
for all small $t$, since $|x_t|\sim 2bt$ and $K>1$.
Since $S(x_t)=t^K e_2$, Lipschitz continuity gives
$|S(y)|=O(t^K)$, whence $|z|=O(t)$. The second coordinate of
$y=S(y)+DG(z)$ yields $z_2/t\to1$ uniformly. All cluster matrices of
$DS$ have first row $(1,0)$ by \eqref{eq:cofactor}.
Integration along segments from $x_t$
therefore gives $S_1(y)/t^K=X_1+o(1)$. The identity $S(y)=A(z)$
forces $z_1/t\to \chi$, proving the locally uniform convergence.
Applying the same cofactor formula with the limiting direction
$(\chi,1)/\sqrt{1+\chi^2}$ gives uniform convergence of the derivatives to
\[
 \begin{pmatrix}1&0\\ (K-1)\chi/(1+K\chi^2)&0\end{pmatrix}.
\]
The lower left entry $\tau$ is odd and nonconstant on $B_1$.
The oscillating part of the limiting matrix is therefore
$\tau e_2\otimes e_1$, whose squared Frobenius norm is $\tau^2$.
Taking the skew part divides this squared norm by two. Rescaling
back proves both limits, even though $0$ is a Lebesgue point of $DS$.
\end{proof}

\section{Local Sobolev regularity at the maximum}\label{sec:sobolev}
The dimension of the critical set alone does not determine the
integrability of the Hessian. Sciunzi \cite[Examples~5.1--5.2 and Remark~5.3]{Sci14}
compares radial and one-dimensional solutions whose critical sets are
a point and a hyperplane, respectively. Here both types of tangents
occur at an isolated critical point for the same constant forcing.
The distinction is the area of the region where the gradient is
small. For weighted estimates on second derivatives near $p=2$
see Iandoli and Vuono \cite{IV25}.

\begin{corollary}[Sharp Hessian integrability]\label{cor:hessian}
Under the hypotheses of Theorem~\ref{thm:dual-tangents}, let $U_0$ be the
unique tangent at zero and set
\[
 s_*=
 \begin{cases}
 p/(p-2) & \text{if } U_0 \text{ is one-dimensional},\\
 2(p-1)/(p-2) & \text{if } U_0 \text{ is strictly convex}.
 \end{cases}
\]
On every sufficiently small ball $V$ centered at zero the weak Hessian
satisfies
\[
 \big|\{x\in V:|D^2U(x)|>\lambda\}\big|
      \asymp \lambda^{-s_*}\qquad(\lambda\to\infty).
\]
Thus $D^2U\in L^{s_*,\infty}(V)\setminus L^{s_*}(V)$, and
$U\in W^{2,s}(V)$ exactly for $1\le s<s_*$.

For the planar torsion function of Theorem~\ref{thm:ellipse-tangent},
$u\in W^{2,2}_{\loc}(\Omega)$ if and only if $p<4$ or the tangent of
the deficit is strictly convex. In particular, $D^2u$ is locally
square integrable for every $p>2$ on a disk and exactly for $2<p<4$
on a noncircular ellipse.
\end{corollary}

\begin{proof}
Choose $V$ with closure in the neighborhood of
Lemma~\ref{lem:conjugacy}. At $x\ne0$ write $z=DU(x)$, $\rho=|z|$,
$B=D^2F(z)$ and $H=D^2U(x)$. Since $H$ is positive definite and the
eigenvalues of $B$ are $\rho^{p-2}$ and $K\rho^{p-2}$, we have
\[
 \rho^{p-2}\tr H\le \tr(BH)=1\le K\rho^{p-2}\tr H .
\]
Hence $|H|\asymp |DU|^{2-p}$. It remains to measure where the
gradient is small.

If $U_0$ is strictly convex, including the radial case, it is positive
on the unit circle. Euler's identity gives $DU_0(\omega)\cdot\omega
=qU_0(\omega)$ there. The $C^1$ convergence of the rescalings in
Corollary~\ref{thm:unique} therefore gives $|DU(x)|\asymp |x|^\alpha$
near zero. Consequently
\[
 \big|\{x\in V:|DU(x)|<t\}\big|\asymp t^{2(p-1)}
 \qquad(t\downarrow0).
\]

In the rank-one case put $C=D^2G(z)$. By \eqref{eq:dual-hessian},
$C\to 2b\,e_2\otimes e_2$ with $b>0$. Since $\cof C$ is positive
semidefinite and $\tr(\cof C)=\tr C\to2b$, the bounds on $B$ give
$\tr(B\cof C)\asymp\rho^{p-2}$ uniformly in direction. Using
$\det C=\det B$ yields
\[
 \det D^2U^*(z)=\det(B+C)
      =2K\rho^{2p-4}+\tr(B\cof C)\asymp\rho^{p-2}.
\]
By local conjugacy, $DU$ is injective on $V$ and its image contains
$B_t(0)$ for all sufficiently small $t$. Off zero its inverse is the
smooth map $DU^*$. Changing variables on the punctured disk gives
\begin{equation}\label{eq:gradientvolume}
 \bigl\lvert\{x\in V:|DU(x)|<t\}\bigr\rvert
   =\int_{B_t(0)}\det D^2U^*(z)\,dz
   \asymp \int_0^t\rho^{p-2}\rho\,d\rho
   \asymp t^p .
\end{equation}

For comparison, the one-dimensional profile $|x_1|^q/q$ itself has a
whole line of critical points and gradient sublevel area of order
$t^{p-1}$ in $V$. Formula~\eqref{eq:gradientvolume} concerns the
solution with an isolated minimum.

In either case of the corollary $\{|H|>\lambda\}$ lies between the gradient sublevel
sets with $t=c_1\lambda^{-1/(p-2)}$ and $t=c_2\lambda^{-1/(p-2)}$
for suitable $0<c_1<c_2$. This proves both tail bounds for the
classical Hessian off zero. Since $s_*>1$, they give $H\in L^1(V)$.
Integration by parts on $V\setminus\overline B_\varepsilon$ against
compactly supported test functions identifies $H$ with the weak
Hessian on $V$, as the inner boundary term is
$O(\varepsilon\sup_{\partial B_\varepsilon}|DU|)$. The upper tail
bound gives the weak endpoint, and the layer cake formula gives the
claimed range of strong integrability, with logarithmic divergence
at $s=s_*$.

For torsion, $D^2u=-D^2U$ near the maximum and $u$ is smooth elsewhere
in $\Omega$. The strictly convex case has $s_*>2$ for every $p>2$,
whereas $p/(p-2)>2$ exactly for $p<4$. The disk has radial tangent
and \eqref{eq:ellipse-tangent} gives the one-dimensional tangent on
every noncircular ellipse.
\end{proof}

For a smooth source and a $C^{0,1/(p-1)}$ gradient,
Nguyen and Truong \cite[Theorem~1.1]{NT26} obtain $C^1$ regularity
of gradient compositions smooth off the origin and positively
homogeneous of degree greater than $p-1$. The map $A$ has degree
exactly $p-1$. In the rank-one case $S$ is differentiable at zero
but $DS$ is discontinuous there. The profile on displaced balls
determines the strong endpoint for $D^2S$.

\begin{corollary}[Second derivatives of the stress]\label{cor:stresssecond}
In the second alternative of Theorem~\ref{thm:dual-tangents}, let
$S=A(DU)$ and $q=p/(p-1)$. On every sufficiently small ball $V$
centered at the minimum,
\[
 D^2S\in L^{q,\infty}(V),\qquad D^2S\notin L^q(V).
\]
In particular, $S\in W^{2,r}(V)$ for $1\le r<q$. The same conclusions
hold for $\A=-S$ at the center of every noncircular ellipse.
\end{corollary}
\begin{proof}
First we show that $|D^2S(x)|\le C/|S(x)|$ off the minimum.
Take $V$ small enough that the Lipschitz bound $\sqrt K$ of
Lemma~\ref{lem:conjugacy} holds on $2V$. For $x\in V\setminus\{0\}$
put $m=|S(x)|$ and
\[
 v(X)=m^{-q}\big(U(x+mX)-U(x)\big),\qquad |X|<(2\sqrt K)^{-1}.
\]
Since $m\le\sqrt K\,|x|$, the points $x+mX$ lie in $2V\setminus\{0\}$.
We have $\Delta_p v=1$ and
\[
 A(Dv(X))=m^{-1}S(x+mX),\qquad
 \tfrac12\le |A(Dv(X))|\le\tfrac32 .
\]
The rescaled stress is uniformly Lipschitz, hence so is $Dv$ by
smooth inversion away from zero. Each $w=\partial_i v$ satisfies
$\diver(D_z A(Dv)Dw)=0$ with uniformly elliptic Lipschitz coefficients.
Interior Schauder estimates on smaller concentric balls first bound
$D^2v$ in $C^{0,1/2}$ and hence the coefficients in $C^{1,1/2}$.
A second application bounds $D^3v(0)$. Thus
$m|D^2S(x)|=|D^2(A(Dv))(0)|\le C$.

Since $|S|=|DU|^K$, estimate~\eqref{eq:gradientvolume} in
Corollary~\ref{cor:hessian} gives, for large $\lambda$,
\[
 \big|\{x\in V\setminus\{0\}:|D^2S(x)|>\lambda\}\big|
 \le \big|\{x\in V:|DU(x)|<(C/\lambda)^{1/K}\}\big|
 \le C'\lambda^{-p/K}.
\]
Here $p/K=q>1$, so the classical second derivatives are integrable.
They are also the weak derivatives of $DS$, since integration by
parts outside $B_\varepsilon$ gives a boundary term of order
$O(\varepsilon)$ by boundedness of $DS$.

For the failure of strong integrability use the coordinates and centers
of Proposition~\ref{prop:layers}. Put $B_t^*=B_{t^K}(x_t)$.
The $C^1$ convergence in \eqref{lay:profile} and the nonconstant
derivative of the limit give
\[
 \av_{B_t^*}|DS-(DS)_{B_t^*}|^q\ge c>0
\]
for all small $t>0$. These balls avoid zero, so Poincar\'e's inequality
gives $\int_{B_t^*}|D^2S|^q\ge c\,t^{K(2-q)}$.
Since $x_t=D(F+G)(0,t)$ and $D^2(F+G)(0)=2b\,e_2\otimes e_2$,
the derivative of $x_t\cdot e_2$ tends to $2b>0$. For $d\le t\le 2d$
the projected centers therefore cover an interval of length at least
$bd$ for small $d$. Selecting projections spaced by $3(2d)^K$ gives
at least $c\,d^{1-K}$ disjoint balls $B_t^*$, all contained in
$B_{Cd}(0)$. Summing yields
\[
 \int_{B_{Cd}(0)}|D^2S|^q
 \ge c\,d^{1-K+K(2-q)}=c,
\]
since $K(q-1)=1$. This contradicts absolute continuity of the integral
if $D^2S\in L^q(V)$.
\end{proof}

\appendix
\section{Periods and the angular kernel}\label{app:period}
We give a direct calculation of the two facts about the support
function equation used in Theorem~\ref{thm:profiles} and
Lemma~\ref{lem:linear}. For the geometric classification and the
linearized kernel see \cite{Andrews03} and
\cite[Theorem~1.1, Proposition~2.2(4) and Lemma~2.10]{CS22}.

\begin{lemma}\label{lem:period}
Let $p>2$ and $K=p-1$. A nonconstant positive solution of
$h''+h=h^{1-2p}$ has energy
\[
 E=(h')^2+h^2+\frac{h^{-2K}}K>E_0:=\frac pK.
\]
At each $E>E_0$ there is exactly one such solution up to translation
of the angular variable. Its least period $\mathcal P(E)$ satisfies
\[
 \mathcal P'(E)>0,\qquad
 \lim_{E\downarrow E_0}\mathcal P(E)=\frac{2\pi}{\sqrt{2p}},\qquad
 \lim_{E\to\infty}\mathcal P(E)=\pi .
\]
If $2\pi$ is a period of $h$, the $2\pi$-periodic solutions of
$\psi''+(1+(2p-1)h^{-2p})\psi=0$ are precisely the multiples of $h'$.
\end{lemma}
\begin{proof}
The energy is constant by differentiation. The potential
$V(y)=y^2+y^{-2K}/K$ is strictly convex for $y>0$, has minimum
$E_0$ at $y=1$, and tends to infinity at both ends. For each
$E>E_0$ there are two simple turning points $y_-<1<y_+$.
Starting at $y_+$ with zero velocity determines the solution uniquely.
Reflection at each turning point gives the least period
\[
 \mathcal P(E)=2\int_{y_-}^{y_+}\frac{dy}{\sqrt{E-V(y)}}.
\]

\sub{A transform of the period}
Set $L=p\log(E/E_0)$, $M=K^K/p^p$, $g(x)=x^K(1-x)$ on $(0,1)$,
and $T(L)=\mathcal P(E)$. The substitution $x=y^2/E$ gives
\[
 T(L)=\int_{\{g(x)>Me^{-L}\}}
     \frac{dx}{\sqrt{x(1-x)}\,\sqrt{1-Me^{-L}/g(x)}} .
\]
Here $M=\max_{(0,1)}g$. For $s>0$ put
$D(s)=s\int_0^\infty e^{-sL}T(L)\,dL$. Interchange the nonnegative
integrals and set $u=L-\log(M/g(x))$ in the inner integral. It equals
$(g(x)/M)^s\int_0^\infty e^{-su}(1-e^{-u})^{-1/2}\,du$ before
multiplication by $s$. Thus the beta integral gives
\begin{align*}
 D(s)&=sM^{-s}\mathrm B(s,\tfrac12)\,
                 \mathrm B(Ks+\tfrac12,s+\tfrac12)\\
     &=\sqrt\pi\,M^{-s}
       \frac{\Gamma(s+1)\Gamma(Ks+\tfrac12)}{\Gamma(ps+1)}.
\end{align*}

\sub{Positivity}
For $t,a>0$ let $f_t(a)=(e^{t/a}-1)^{-1}$. The integral formula
$(\log\Gamma)''(z)=\int_0^\infty t e^{-zt}/(1-e^{-t})\,dt$
for $z>0$ yields
\[
 (\log D)''(s)=\int_0^\infty t e^{-st}Q(t)\,dt,\qquad
 Q(t)=f_t(1)+f_t(2K)-f_t(K)-f_t(K+1).
\]
In particular the term from $\Gamma(Ks+\tfrac12)$ uses
$e^{-t/(2K)}/(1-e^{-t/K})=f_t(2K)-f_t(K)$.
For $y=t/(2a)>0$ we have
\[
 f_t''(a)=\frac{t}{2a^3\sinh^2 y}\,(y\coth y-1)>0 .
\]
The increment on $[K,2K]$ exceeds that on $[1,K+1]$ since the
intervals have the same length and $K>1$. Thus $Q(t)>0$.
The expansion $f_t(a)=a/t-1/2+O(t)$ at zero and exponential
decay at infinity show that $\omega(t)=Q(t)/t$ is bounded and
integrable on $(0,\infty)$.

Stirling's formula gives $D(s)\to T_0=\pi\sqrt{2/p}$ as
$s\to\infty$. The difference of $\log D(s)$ and the Laplace transform
of $\omega$ has zero second derivative and finite limit $\log T_0$
at infinity, so
\[
 D(s)=T_0\exp\left(\int_0^\infty e^{-st}\omega(t)\,dt\right).
\]
Define $\Phi(t)=\sum_{j\ge1}\omega^{*j}(t)/j!$, with convolution on the
positive half-line. The series converges in $L^1$ and uniformly since
$\|\omega^{*j}\|_\infty\le\|\omega\|_\infty\|\omega\|_1^{j-1}$.
Its sum is continuous and strictly positive for $t>0$. Expanding
the exponential and using uniqueness of the Laplace transform gives
\[
                  T(L)=T_0\left(1+\int_0^L\Phi(t)\,dt\right).
\]
The equality holds for all $L>0$ by continuity of the period
integral, which follows by removing the square-root singularities
at the simple turning points. Hence $T'(L)>0$ and $T(0+)=T_0$.
Finally $T(\infty)=T_0(1+\|\Phi\|_1)=D(0+)=\pi$, the last value
following from the gamma quotient.

\sub{The periodic kernel}
Write $h_E$ for the solution starting at its maximum. The fields
$h_E'$ and $\partial_E h_E$ solve the linearized equation and are
independent since $h_E'(0)=0$ and
$\partial_E h_E(0)=1/V'(y_+)>0$. Differentiating
$h_E(\theta+k\mathcal P(E))=h_E(\theta)$ with a fixed integer $k\ge1$
gives
\[
 (\partial_E h_E)(\theta+k\mathcal P(E))
   =(\partial_E h_E)(\theta)-k\mathcal P'(E)h_E'(\theta).
\]
If $k\mathcal P(E)=2\pi$, strict positivity of $\mathcal P'(E)$
excludes any nonzero component of $\partial_E h_E$ from a periodic
solution.
\end{proof}

\section*{Acknowledgments}

This work was supported in part by a grant of access to OpenAI models
through the ChatGPT for Academic Researchers program.

\end{document}